\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\setlist{leftmargin=2.2em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\fF}{\mathfrak{F}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\sP}{\mathsf{P}}
\newcommand{\fN}{\mathfrak{N}}
\newcommand{\ft}{\mathfrak{t}}
\newcommand{\ff}{\mathfrak{f}}
\newcommand{\vp}{\varpi}
\newcommand{\gb}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}}
\newcommand{\tr}{\tilde r}
\newcommand{\bh}{\mathbf{h}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Dp}{D_+}
\newcommand{\Dm}{D_-}
\newcommand{\mup}{\mu_+}
\newcommand{\mum}{\mu_-}

\title[A two-variable family containing the fifth-order mock theta functions, V]{A two-variable family containing the fifth-order mock theta functions, V: the sign twist at the fixed point}
\author{Mario Klingemann}
\address{Munich, Germany}
\date{30 December 2026}

\begin{document}

\begin{abstract}
The family $\mathfrak{F}(z,y;q)=\sum_{n\ge0}z^nq^{n(n+1)/2}(y;q)_n$ of the earlier parts, at the fixed point $y=-q^{1/2}$ of the inversion, contains the fifth-order mock theta functions $\varphi_0$, $\varphi_1$ at $z=q^{\mp1/2}$. We study the pair at $z=-1$, $z=-q$. Its law under $\tau\mapsto-1/\tau$ has a matrix $M$ of state integrals that is not elementary, but $M(\tau)M(-1/\tau)$ is an involution with the eigenvalues $+1$ and $-1$. So half of the pair is determined by the integrals and half is free, on both sides of the real axis. Above the axis the pair is equivalent to two single sums of tails, one with a theta series and one with a false theta series as leading term; the second is the rigid half and equals a combination of four kernel integrals. Below the axis, where the series diverge, the continued law splits into two scalar laws. We write the kernel integrals as sums of Nahm type with partial theta weights, prove four identities between power series, and obtain both components in closed form: the law is solvable, and half of every solution is one explicit sum of tails with integer coefficients, whose terms are those of the free half above the axis. The free half below the axis is the subject of Part~VI. The results are formalised in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}

\subsection*{The question}
This is the fifth part of a series (\cite{I}, \cite{II}, \cite{III}, \cite{IV}) on the family
\[
\fF(z,y;q)=\sum_{n\ge0}z^n\,q^{n(n+1)/2}\,(y;q)_n .
\]
Part~II showed that the modular group acts on the family, with matrices of state integrals, and that the point $y=-q^{1/2}$ is fixed by the inversion $\tau\mapsto-1/\tau$ ($q=e^{2\pi i\tau}$). At that point the values $z=q^{\mp1/2}$ give Ramanujan's fifth-order mock theta functions $\varphi_0$, $\varphi_1$, and for them the matrix of state integrals is elementary: it is $(-i\tau)^{-1/2}$ times the involution of the Rogers--Ramanujan functions. Part~III continued their law to the lower half-plane, where it has exactly one solution, a pair of false theta functions.

Here we take the next simplest values, $z=-1$ and $z=-q$: with $r=q^{1/2}$,
\[
u(r)=\sum_{n\ge0}(-1)^n\,r^{n^2+n}\,(-r;r^2)_n,\qquad v(r)=\sum_{n\ge0}(-1)^n\,r^{n^2+3n}\,(-r;r^2)_n ,
\]
the same sums as $\varphi_0$, $\varphi_1$ with a sign $(-1)^n$ and another power of $r$. We call the pair the \emph{sign twist}. Its law is $w(r)=N(\tau)+M(\tau)\,w(\tr)$, $w=(u,v)^{\mathsf T}$, $\tr=e^{-\pi i/\tau}$, with two kernel integrals $N$ and four state integrals $M$ (Proposition \ref{prop:law}). The matrix $M$ is not elementary. But $E=M(\tau)\,M(-1/\tau)$ is an involution with the eigenvalues $+1$ and $-1$, on both sides of the real axis. This paper works out what that means.

\subsection*{Results}
\emph{Half rigid, half free} (Section \ref{sec:H}). For a law $G=N+M\,G'$ whose double $E=MM'$ is an involution, the part of a solution in the eigenspace of $-1$ is determined by $N$ and $M$, and the part in the eigenspace of $+1$ is free up to solutions of the homogeneous law, provided one condition on $N$ holds (Proposition \ref{prop:H}, Corollary \ref{cor:scalar}). For $\varphi_0$, $\varphi_1$ the two cases occur on the two sides of the real axis. For the sign twist they occur together.

\emph{Two single sums} (Theorem \ref{thm:single}). With the partial sums $T_n$ of the series of $1/(-r;r^2)_\infty$,
\[
\mu_+=\sum_{n\ge0}\eps'_n\,r^{n(n+1)/2}\,T_n,\qquad\mu_-=\sum_{n\ge0}\eps_n\,r^{n(n+1)/2}\,T_n,
\]
where $\eps=(+,+,-,-)$ and $\eps'=(+,-,-,+)$ have the period $4$, the pair is $2u=\mu_+A_1+\mu_-B_1$, $2rv=\mu_-A_3-\mu_+A_2$, with four sums $A_1,B_1,A_2,A_3$ of Nahm type that carry the same signs. Each of $\mu_\pm$ is a leading term divided by $(-r;r^2)_\infty$ minus a sum of tails; the leading term of $\mu_+$ is a theta series, that of $\mu_-$ a false theta series (Corollary \ref{cor:leading}).

\emph{Above the axis} (Theorem \ref{thm:above}). The two sums are the two halves of the law: $\mu_\pm(r)=n_\pm(\tau)+\lambda_\pm(\tau)\,\mu_\pm(\tr)$ with $\lambda_+\lambda_+'=1$ and $\lambda_-\lambda_-'=-1$. So $\mu_-$, the one with the false theta leading term, is rigid: it equals $\frac12(n_-+\lambda_-n_-')$, a combination of four kernel integrals. And $\mu_+$ is free: after division by an eta function it satisfies $g(\tau)-g(-1/\tau)=n(\tau)$, the shape of a mock theta law.

\emph{Below the axis} (Theorems \ref{thm:directions}, \ref{thm:kernel}, \ref{thm:components}). There the series $u$, $v$ do not converge, and the question is which functions solve the continued law (Definition \ref{def:continued}). The matrix $M$ maps two explicit directions $V_+$, $V_-$ to themselves, and the multipliers are the same functions of $\tau$ as above the axis with their roles exchanged: the multiplier of the free half above is that of the rigid half below. The two kernel integrals are sums of Nahm type in $R=1/r$ with partial theta weights, bilinear with series in $\sP=1/\tr$, and with one Mordell integral. Their components along the two directions are
\[
n_-=\tfrac12\bigl[\ft(R)-\rho_-\,\ft(\sP)\bigr],\qquad n_+=R^{1/6}\ff^{-2}\mu(\tfrac12;\tau)+\tfrac12\Delta(R)-\tfrac12\rho_+\Delta(\sP),\qquad n_++\rho_+n_+'=0,
\]
where
\[
\ft(t)=-\sum_{n\ge0}\eps'_n\,t^{-n(n+1)/2}\sum_{m>n}\frac{t^{m^2}}{(t^2;t^2)_m}=-(-t;t^2)_\infty\sum_{k\ge0}\frac{(-1)^k\,t^{2k^2+3k+1}}{(t^2;t^2)_k\,(1+t^{2k+1})}
\]
is a sum of tails. Hence (Corollary \ref{cor:rigid}): the continued law is solvable; $N+M\,N'=\ft(R)\,V_-(R)$; and every solution is $\frac12\ft(R)V_-(R)$ plus a multiple of $V_+(R)$. Half of every solution is one explicit power series with integer coefficients. Its terms are the terms of the free half $\mu_+$ above the axis, with the theta series removed (Remark \ref{rem:tails}).

\emph{Four identities} (Theorem \ref{thm:four}). The reduction rests on four identities between power series in one variable: two product formulas, the two forms of $\ft$ displayed above, and the evaluation of sums of Rogers--Ramanujan type whose terms are weighted by partial sums of two theta-like series. One of them is proved here by comparing two formulas for the same state integral.

\subsection*{What is new, and what is not}
By the search described in Section \ref{sec:comp}, the pair $u$, $v$ was not found in the literature; the nearest relatives are two false theta identities of the Lost Notebook with $(-q;q^2)_n$ in the numerator \cite[Entry 11.5.1]{AB1}. Sums of tails are classical since Ramanujan, but the identities that were found take tails of partial products; Theorem \ref{thm:single} and the two forms of $\ft$ have tails of a series weighted by a character and by $r^{\pm n(n+1)/2}$, and were not found. The identity of the literature that is closest in shape to Theorem \ref{thm:single} is Ramanujan's `generalized modular relation' of page 27 of the Lost Notebook \cite[Entry 7.2.2]{AB2}, \cite[(1.1)]{DK}. A law that is half rigid and half free was not found either; in the nearest framework known to us \cite{CCFR} the square of the matrix is a scalar. Known and used: Euler's and Gauss's identities, the transformation of $\eta$ and of Weber's function, Mordell's reciprocity, and the Casoratian of the Nahm-type sums \cite[(2.3)]{II}, which is also in \cite[Section 6]{DK}. We do not claim that the functions $\mu_\pm$ or $\ft$ are new as objects of some other theory; we could not identify them.

\subsection*{What is assumed}
The paper uses Parts II and III: the exact formula with the second variable \cite[Theorem 9.3]{II}, the frame under the inversion \cite[Theorem 10.1]{II}, the formula of the state integral as a bilinear form \cite[(2.2)]{II} with its continuation \cite[Proposition 4.2]{II}, and the integrals below the axis \cite[Lemma 11.2, Theorem 12.1]{III}. The proofs of those parts, like the proofs here, were produced with AI systems (see the end of the paper); they are formalised in Lean, and have not been checked by a human mathematician.

\subsection*{What is not in this part}
The free half below the axis. Part~VI shows that $n_+=\frac12[W(R)-\rho_+W(\sP)]$ for a power series $W$ made of a second sum of tails and an Appell--Lerch sum, which is a mock theta function of the second order, so that the kernel integrals are a coboundary $N=G(R)-M\,G(\sP)$ of a vector of $q$-series; and it determines all solutions and the one of slowest growth. Also not here: an identification of $\mu_+$ above the axis.

\subsection*{Plan}
Section \ref{sec:setting}: the pair, the integrals, the law. Section \ref{sec:H}: laws whose double is an involution. Section \ref{sec:single}: the two single sums. Section \ref{sec:above}: above the axis. Section \ref{sec:directions}: the two directions below the axis. Section \ref{sec:kernel}: the kernel integrals as sums. Section \ref{sec:identities}: the four identities. Section \ref{sec:components}: the two components, the rigid half, solvability. Section \ref{sec:comp}: formalisation, computations, the literature search, concordance.

\section{The sign twist and its law}\label{sec:setting}

\subsection{Notation}
Throughout, $\tau\in\C\setminus(-\infty,0]$, $b=\tau^{1/2}$ with $\re b>0$, and
\[
r=e^{\pi i\tau},\qquad\tr=e^{-\pi i/\tau},\qquad q=r^2=e^{2\pi i\tau},\qquad p=\tr ,
\]
with the fractional powers $r^\alpha=e^{\pi i\tau\alpha}$ and $\tr^\alpha=e^{-\pi i\alpha/\tau}$. In Sections \ref{sec:setting} to \ref{sec:above}, $\tau\in\HH$, so that $|r|<1$ and $|\tr|<1$. A prime on a function of $\tau$ means the function at $-1/\tau$: $f'(\tau)=f(-1/\tau)$; so $r'=\tr$, and $f''=f$. For a series in $r$ a prime means the same series in $\tr$.

As in Part~II \cite[Section 9]{II}, $\fF(z,y;q)=\sum_{n\ge0}z^nq^{n(n+1)/2}(y;q)_n$. The \emph{sign twist at the fixed point} is the pair
\begin{equation}\label{eq:uv}
\begin{aligned}
u(r)&=\fF(-1,-r;r^2)=\sum_{n\ge0}(-1)^n\,r^{n^2+n}\,(-r;r^2)_n ,\\
v(r)&=\fF(-r^2,-r;r^2)=\sum_{n\ge0}(-1)^n\,r^{n^2+3n}\,(-r;r^2)_n ,
\end{aligned}
\qquad w=\begin{pmatrix}u\\v\end{pmatrix}.
\end{equation}
The fifth-order mock theta functions $\varphi_0(r)=\fF(r^{-1},-r;r^2)$ and $\varphi_1(r)=r\,\fF(r,-r;r^2)$ are the same sums with $z=q^{\mp1/2}$ in place of $z=-1$ \cite[Section 11]{II}. More generally let
\begin{equation}\label{eq:Uj}
U_j=\fF(-r^{2j},-r;r^2)=\sum_{n\ge0}(-1)^n\,r^{n^2+n+2jn}\,(-r;r^2)_n\qquad(j\ge0),
\end{equation}
so that $u=U_0$ and $v=U_1$.

\subsection{The integrals}
Faddeev's function is $\Phi_b(s)=(-q^{1/2}e^{2\pi bs};q)_\infty/(-p\,e^{2\pi s/b};p^2)_\infty$ for $\tau\in\HH$; it continues to $\tau\in\C\setminus(-\infty,0]$ \cite[Section 5]{I}, and $\Phi_b(0)=(-q^{1/2};q)_\infty/(-p;p^2)_\infty=q^{1/48}p^{-1/24}$, because Weber's function $q^{-1/48}(-q^{1/2};q)_\infty$ is invariant under $\tau\mapsto-1/\tau$. Let
\begin{equation}\label{eq:IJ}
I(v)=\int_L\frac{e^{-\pi is^2+2\pi vs}}{\Phi_b(s)}\,ds,\qquad J(v)=\int_{L_0}\frac{e^{-\pi is^2+2\pi vs}}{\Phi_b(s)\,\bigl(1-e^{2\pi s/b}\bigr)}\,ds ,
\end{equation}
where $I$ is the state integral of Parts I and II, and $L_0$ is a line that is admissible for the strip $0$ in the sense of \cite[Section 9]{II} at $\kappa=0$: it passes between the poles $-ib$ and $0$ of the kernel $1/(1-e^{2\pi s/b})$ and above the poles of $1/\Phi_b$. In the notation of \cite[(9.3)]{II}, $J=J_0$ with $\tilde w=-1$. (This is not the kernel integral of Part~I, whose kernel is $1/(1+e^{2\pi s/b})$.) Let
\begin{equation}\label{eq:NM}
\begin{gathered}
a_1=\frac{1+\tau}2,\qquad\nu=\frac ib\,q^{1/48}\,p^{-1/24},\qquad N(\tau)=\nu\begin{pmatrix}J(a_1/b)\\[2pt]J\bigl((a_1+\tau)/b\bigr)\end{pmatrix},\\[4pt]
M(\tau)=\nu\begin{pmatrix}I\bigl((a_1-1)/b\bigr)&-p\,I(a_1/b)\\[2pt]I\bigl((a_1+\tau-1)/b\bigr)&-p\,I\bigl((a_1+\tau)/b\bigr)\end{pmatrix}.
\end{gathered}
\end{equation}
The four arguments of $I$ are $(b-1/b)/2$, $(b+1/b)/2$, $(3b-1/b)/2$ and $(3b+1/b)/2$.

\begin{proposition}[The law]\label{prop:law}
\begin{itemize}
\item[(i)] For $\tau\in\HH$: $\ w(r)=N(\tau)+M(\tau)\,w(\tr)$.
\item[(ii)] $N$ and $M$ are holomorphic on $\C\setminus(-\infty,0]$, and
\[
\det M(\tau)=-\frac1\tau\,\Bigl(\frac{\tr}{r}\Bigr)^{4/3},\qquad\det\bigl(M(\tau)\,M(-1/\tau)\bigr)=-1 .
\]
\end{itemize}
\end{proposition}

\begin{proof}
(i) We use \cite[Theorem 9.3]{II} with $k=0$ at the point $P=(a,c_0,x)=(\frac12,-\frac\tau2,\tau)$. In the notation there, $\kappa=c_0+\frac x2=0$, which lies outside $\Xi(x)$ \cite[Section 11]{II}; $z=e^{2\pi ia}=-1$, $y=-q^{1/2}=-r$, $a_1=a-c_0=(1+\tau)/2$, $\tilde w=e^{2\pi ic_0/x}=-1$ and $T=e^{\pi i(2a-1)/x}=1$. By \cite[(9.2)]{II},
\[
\nu(P)=\frac{i\,\Phi_b(0)}{b\,q^{1/8}}\;e^{-\pi i/2}\;e^{\pi i\tau/4}\,e^{\pi i/2}=\frac ib\,q^{1/48}p^{-1/24}=\nu .
\]
The dual series are $\fF(-T,\tilde wp;p^2)=\fF(-1,-\tr;\tr^2)=u(\tr)$ and $\fF(-p^2T,\tilde wp;p^2)=v(\tr)$. So \cite[(9.5)]{II} is the first row of the law. For the second row replace $a$ by $a+\tau$: then $z=-q$, the left side is $v(r)$, $a_1$ becomes $a_1+\tau$, and $T$, $\tilde w$ and $\nu$ do not change (the factor $e^{-\pi ia}e^{-2\pi iac_0/x}$ of $\nu$ is multiplied by $e^{-\pi i\tau}e^{\pi i\tau}=1$).

(ii) By \cite[Proposition 9.4 (i)]{II} the functions $\nu I$ and $\nu J$ are meromorphic in $(a,\kappa,x)$ for $x\in\C\setminus(-\infty,0]$, with poles at most at $\kappa=(m+\frac12)x+n+\frac12$, $m,n\ge0$; for $\kappa=0$ these are the points $x=-(2n+1)/(2m+1)$, which are not in the cut plane. The matrix $M$ is the transpose of the lower right block of the matrix $W(P)$ of \cite[Section 10]{II}: there $R$ has the lower block $\bigl(\begin{smallmatrix}0&1\\-p&0\end{smallmatrix}\bigr)$ at this point. By the proof of \cite[Theorem 10.1 (iii)]{II}, $\det W=\tilde w^2pT\,\delta_y^2\,(-2\mu)\,\tilde\zeta_1p^{1/2}$, with $\delta_y$, $\mu$, $\tilde\zeta_1$ as in Lemma \ref{lem:block} below: $\delta_y^2=(\tr/r)^{1/3}/(2\tau)$ and $(-2\mu)\tilde\zeta_1p^{1/2}=-2/r$. This gives $\det M$ for $\tau\in\HH$, and then on the cut plane. Under $\tau\mapsto-1/\tau$ the numbers $r$ and $\tr$ are exchanged, so $\det M\cdot\det M'=(-1/\tau)\cdot\tau=-1$.
\end{proof}

\begin{remark}[The sign twist of $\psi_1$]\label{rem:psistar}
The function $F(-1;q)=\sum_{n\ge0}(-1)^nq^{n(n+1)/2}(-q;q)_n$, the sign twist of the fifth-order function $\psi_1$ in the family of Part~I, leads to the same pair. The exact formula \cite[(2.1)]{II} at $a=\frac12$ has $T=1$ and the dual series $\cW(1;p)=u(-p)$ and $\cW(p^2;p)=v(-p)$, so
\[
F(-1;q)=P\,\Bigl[J_{\mathrm I}\bigl(\tfrac1{2b}\bigr)-I\bigl(-\tfrac1{2b}\bigr)\,u(-p)+p\,I\bigl(\tfrac1{2b}\bigr)\,v(-p)\Bigr],
\]
with $P$ and the kernel integral $J_{\mathrm I}$ of Part~I. What is said below about $(u,v)$ is therefore also a statement about the dual side of $F(-1;q)$.
\end{remark}

\subsection{Sums with signs of period $4$}
Let
\begin{equation}\label{eq:G}
G(x)=G(x;r)=\sum_{m\ge0}\frac{x^m\,r^{m(m+1)/2}}{(r^2;r^2)_m},
\end{equation}
an entire function of $x$; in the notation of \cite[Section 2]{II}, $G(x;r)=H(xr^{1/2};r^2)$. Let $\eps=(\eps_m)_{m\in\Z}$ and $\eps'=(\eps'_m)_{m\in\Z}$ be the sequences of period $4$ with
\[
(\eps_0,\eps_1,\eps_2,\eps_3)=(+1,+1,-1,-1),\qquad(\eps'_0,\eps'_1,\eps'_2,\eps'_3)=(+1,-1,-1,+1),
\]
that is $\eps_m=\re\bigl((1-i)\,i^m\bigr)$ and $\eps'_m=\re\bigl((1+i)\,i^m\bigr)$. Let
\begin{equation}\label{eq:AB}
\begin{aligned}
A_1&=\sum_{m\ge0}\frac{\eps_m\,r^{m(m+1)/2}}{(r^2;r^2)_m},&B_1&=\sum_{m\ge0}\frac{\eps'_m\,r^{m(m+1)/2}}{(r^2;r^2)_m},\\
A_3&=\sum_{m\ge0}\frac{\eps_m\,r^{m(m+3)/2}}{(r^2;r^2)_m},&A_2&=\sum_{m\ge0}\frac{\eps'_m\,r^{m(m+3)/2}}{(r^2;r^2)_m}.
\end{aligned}
\end{equation}
Since $i^m=\frac12\bigl[(1+i)\eps_m+(1-i)\eps'_m\bigr]$,
\begin{equation}\label{eq:Gi}
G(\pm i)=\tfrac12\bigl[(1\pm i)A_1+(1\mp i)B_1\bigr],\qquad G(\pm ir)=\tfrac12\bigl[(1\pm i)A_3+(1\mp i)A_2\bigr].
\end{equation}
For real $r$ this says $G(i)=a+ib$ with $A_1=a+b$, $B_1=a-b$, and $G(ir)=c+id$ with $A_3=c+d$, $A_2=c-d$. We put
\begin{equation}\label{eq:rows}
\Dp=\begin{pmatrix}A_1\\-A_2/r\end{pmatrix},\qquad\Dm=\begin{pmatrix}B_1\\A_3/r\end{pmatrix},\qquad m_+=\bigl(A_3,\;-r\,B_1\bigr),\qquad m_-=\bigl(A_2,\;r\,A_1\bigr).
\end{equation}

\section{Laws whose double is an involution}\label{sec:H}

The law of Proposition \ref{prop:law} relates a function to itself at $-1/\tau$. Applied twice it gives a linear condition. For the mock theta functions $\varphi_0,\varphi_1$ the matrix of the law is $(-i\tau)^{-1/2}$ times an involution, and the double of the law is empty above the real axis and determines the solution below it \cite[Proposition 3.1]{III}. For the sign twist the double is an involution with both eigenvalues, and the two cases occur together. The general statement is the following.

\begin{proposition}\label{prop:H}
Let $\mathcal D\subset\C\setminus\{0\}$ be a set that is mapped to itself by $\tau\mapsto-1/\tau$. Let $N$ be a function on $\mathcal D$ with values in $\C^n$ and $M$ a function with values in the invertible $n\times n$ matrices, and let $E=M\,M'$. Suppose that $E^2=1$. Consider the law
\begin{equation}\label{eq:lawG}
G=N+M\,G'\qquad\text{on }\mathcal D
\end{equation}
for functions $G:\mathcal D\to\C^n$.
\begin{itemize}
\item[(i)] Every solution satisfies $(1-E)\,G=N+M\,N'$.
\item[(ii)] A solution exists if and only if $(1+E)(N+M\,N')=0$, and then
\[
G_c=\tfrac34\,N+\tfrac14\,E\,N+\tfrac12\,M\,N'
\]
is a solution.
\item[(iii)] If $G$ is a solution, the solutions are the functions $G+D$ with $D=M\,D'$; such $D$ satisfy $D=E\,D$.
\item[(iv)] If $E=-1$, the solution is unique: $G=\frac12(N+M\,N')$. If $E=+1$, a solution exists if and only if $N+M\,N'=0$, and the law does not restrict the solutions further than \eqref{eq:lawG} itself.
\end{itemize}
\end{proposition}

\begin{proof}
(i) Insert the law at $-1/\tau$ into the law at $\tau$: $G=N+M(N'+M'G)=N+MN'+EG$. (ii) If a solution exists, multiply (i) by $1+E$; since $E^2=1$ the left side vanishes. Conversely, $E'=M'M$ satisfies $M\,E'=E\,M$, so
\[
N+M\,G_c'=N+\tfrac34\,MN'+\tfrac14\,E\,MN'+\tfrac12\,E\,N ,
\]
and $N+M\,G_c'-G_c=\frac14(1+E)(N+MN')$. (iii) Differences of solutions satisfy $D=MD'$, hence $D=MM'D$. (iv) For $E=-1$, (i) gives $G$, and (ii) shows that it is a solution. For $E=+1$ this is (ii).
\end{proof}

So the eigenvalues of $E$ decide. On the eigenspace of $-1$ the law determines the solution: this part is \emph{rigid}. On the eigenspace of $+1$ the law is a condition on $N$ and leaves the solution \emph{free} up to solutions of the homogeneous law. The next corollary is the form in which this is used.

\begin{corollary}\label{cor:scalar}
In the situation of Proposition \ref{prop:H} let $n=2$, and suppose that there are functions $D_\pm:\mathcal D\to\C^2$, linearly independent at every point, and functions $\lambda_\pm:\mathcal D\to\C^\times$ with
\[
M\,D_\pm'=\lambda_\pm\,D_\pm,\qquad\lambda_+\lambda_+'=1,\qquad\lambda_-\lambda_-'=-1 .
\]
Let $\ell_\pm$ be the rows with $\ell_\pm D_\pm=1$, $\ell_\pm D_\mp=0$, and for a solution $G$ of \eqref{eq:lawG} write $G=g_+D_++g_-D_-$, $N=n_+D_++n_-D_-$, so $g_\pm=\ell_\pm G$ and $n_\pm=\ell_\pm N$. Then:
\begin{itemize}
\item[(i)] $E\,D_\pm=\pm D_\pm$, and $\ell_\pm M=\lambda_\pm\,\ell_\pm'$.
\item[(ii)] The law is equivalent to the two scalar laws $g_\pm=n_\pm+\lambda_\pm\,g_\pm'$.
\item[(iii)] $g_-=\frac12\bigl(n_-+\lambda_-n_-'\bigr)$ for every solution.
\item[(iv)] A solution exists if and only if $n_++\lambda_+n_+'=0$. Then $g_+=\frac12n_+$ is one, and the solutions are $g_+=\frac12n_++s$ with $s=\lambda_+s'$.
\end{itemize}
\end{corollary}

\begin{proof}
(i) $E\,D_\pm=M\,M'D_\pm=M\,\lambda_\pm'D_\pm'=\lambda_\pm'\lambda_\pm D_\pm$. The row $\ell_\pm M$ maps $D_\pm'$ to $\lambda_\pm$ and $D_\mp'$ to $0$, and these two properties characterise $\lambda_\pm\ell_\pm'$. (ii) Apply $\ell_\pm$ to the law; conversely the two scalar laws give the two components of the law in the basis $D_+,D_-$. (iii) Insert the scalar law at $-1/\tau$ into itself: $g_-=n_-+\lambda_-n_-'+\lambda_-\lambda_-'g_-$. (iv) In the same way $g_+=n_++\lambda_+n_+'+g_+$ for a solution; conversely, if $n_++\lambda_+n_+'=0$ then $\frac12n_+$ satisfies the scalar law, because $n_++\lambda_+\cdot\frac12n_+'=\frac12n_+$, and $g_-$ of (iii) satisfies its law, because $n_-+\frac12\lambda_-(n_-'+\lambda_-'n_-)=\frac12(n_-+\lambda_-n_-')$.
\end{proof}

\section{The pair as two single sums}\label{sec:single}

This section is about power series in $r$, $|r|<1$; no integral occurs. Let
\[
T_n=\sum_{m=0}^n\frac{(-r)^m}{(r^2;r^2)_m}\quad(n\ge0),\qquad\cT(x)=\sum_{n\ge0}x^n\,r^{n(n+1)/2}\,T_n .
\]
By Euler's formula $T_n\to1/(-r;r^2)_\infty$ for $n\to\infty$: the $T_n$ are the partial sums of the series of this product.

\begin{theorem}\label{thm:single}
For $|r|<1$:
\begin{itemize}
\item[(a)] $\displaystyle G(ir)\,u-i\,r\,G(i)\,v=\sum_{j\ge0}(-i)^j\,r^{j(j+1)/2}\,G(i\,r^{j+1})=\cT(-i)$.
\item[(b)] $G(i\,r^J)\,G(-i\,r^{J+1})+G(i\,r^{J+1})\,G(-i\,r^J)=2$ for every $J\in\Z$.
\item[(c)] With the notation \eqref{eq:AB}, \eqref{eq:rows} and $w=(u,v)^{\mathsf T}$, let $\mup=m_+w=A_3\,u-r\,B_1\,v$ and $\mum=m_-w=A_2\,u+r\,A_1\,v$. Then
\begin{gather*}
\mup=\sum_{n\ge0}\eps'_n\,r^{n(n+1)/2}\,T_n,\qquad\mum=\sum_{n\ge0}\eps_n\,r^{n(n+1)/2}\,T_n,\\
A_1A_3+A_2B_1=2,\qquad w=\tfrac12\bigl(\mup\,\Dp+\mum\,\Dm\bigr),
\end{gather*}
that is $2u=\mup A_1+\mum B_1$ and $2r\,v=\mum A_3-\mup A_2$. Moreover $m_\pm D_\pm=2$ and $m_\pm D_\mp=0$.
\end{itemize}
\end{theorem}

\begin{proof}
\emph{Step 1: the equation of the series.} Let $U(z)=\sum_{n\ge0}z^nr^{n(n+1)}(-r;r^2)_n$, so that $U_j=U(-r^{2j})$. Splitting off the last factor $1+r^{2n-1}$ of $(-r;r^2)_n$ for $n\ge1$ gives $U(z)=1+z\,r^2\,U(zr^2)+z\,r^3\,U(zr^4)$, and at $z=-r^{2j}$:
\[
U_j+r^{2j+2}\,U_{j+1}+r^{2j+3}\,U_{j+2}=1 .
\]
\emph{Step 2: the equation of $G$.} From $1-r^{2m}$ in the numerator, $G(x)-G(xr^2)=\sum_{m\ge1}x^mr^{m(m+1)/2}/(r^2;r^2)_{m-1}=x\,r\,G(xr)$.

\emph{Step 3: two homogeneous solutions.} Let $h_j=(-i)^jr^{-j(j+1)/2}G(i\,r^j)$. Then
\[
h_j+r^{2j+2}h_{j+1}+r^{2j+3}h_{j+2}=(-i)^jr^{-j(j+1)/2}\bigl[G(ir^j)-i\,r^{j+1}G(ir^{j+1})-G(ir^{j+2})\bigr]=0
\]
by Step 2 at $x=ir^j$. The same holds for $\bar h_j=i^jr^{-j(j+1)/2}G(-i\,r^j)$.

\emph{Step 4: the Casoratian telescopes.} Let $C_j=U_jh_{j+1}-U_{j+1}h_j$. Inserting Steps 1 and 3 for $U_j$ and $h_j$ gives $C_j=h_{j+1}+r^{2j+3}C_{j+1}$, hence for every $J\ge1$
\[
C_0=\sum_{j<J}r^{j(j+2)}\,h_{j+1}+r^{J(J+2)}\,C_J .
\]
\emph{Step 5: the remainder.} $U_J\to1$ and $G(\pm i\,r^J)\to1$ for $J\to\infty$, so $C_J=O(|r|^{-(J+1)(J+2)/2})$ and $r^{J(J+2)}C_J=O(|r|^{(J+2)(J-1)/2})\to0$.

\emph{Step 6.} We have $r^{j(j+2)}h_{j+1}=(-i)^{j+1}r^{j(j+1)/2-1}G(ir^{j+1})$ and $C_0=-(i/r)\,G(ir)\,u-G(i)\,v$. Multiplying by $i\,r$ gives the first equality of (a). For the second, expand $G$: the term with the indices $(j,m)$ is $(-i)^ji^m\,r^{j(j+1)/2+m(m+1)/2+m(j+1)}/(r^2;r^2)_m$; with $n=j+m$ the exponent is $n(n+1)/2+m$ and the sign is $(-i)^n(-1)^m$. The double series converges absolutely.

\emph{(b).} $W_j=h_j\bar h_{j+1}-h_{j+1}\bar h_j$ satisfies $W_j=r^{2j+3}W_{j+1}$ for all $j\in\Z$ (Step 4 without the inhomogeneous term; Steps 2 and 3 hold for every integer $j$, since $G$ is entire), so $r^{J(J+2)}W_J$ does not depend on $J\in\Z$. It equals
\[
\frac ir\,\bigl[G(ir^J)\,G(-ir^{J+1})+G(ir^{J+1})\,G(-ir^J)\bigr],
\]
which tends to $2i/r$ for $J\to\infty$.

\emph{(c).} Multiply (a) by $1-i$. By \eqref{eq:Gi}, $(1-i)\,G(ir)=A_3-i\,A_2$ and $(1-i)\,i\,G(i)=B_1+i\,A_1$, so the left side is $\mup-i\,\mum$. On the right, $(1-i)(-i)^n=\eps'_n-i\,\eps_n$. For real $r$ all series are real, and real and imaginary parts give the two formulas; they are identities of power series with rational coefficients, so they hold for $|r|<1$. By \eqref{eq:Gi}, $G(i)G(-ir)+G(ir)G(-i)=A_1A_3+A_2B_1$, so (b) at $J=0$ is the third formula. It is the determinant, divided by $r$, of the two linear equations $\mup=m_+w$, $\mum=m_-w$ for $u$ and $v$; solving them gives the last formula. The products $m_\pm D_\pm=A_1A_3+A_2B_1$ and $m_\pm D_\mp=0$ are read off from \eqref{eq:rows}.
\end{proof}

\begin{remark}\label{rem:onefunction}
In complex form the pair is one function: $(1-i)\,\cT(-i)=\mup-i\,\mum$. Step 1 is the three-term equation \cite[(9.1)]{II} of the family at $y=-q^{1/2}$, and Steps 3 to 6 are a Casoratian argument for it; only the closed form of the homogeneous solutions is special to this point.
\end{remark}

\begin{corollary}[Leading terms]\label{cor:leading}
Let $t_n=\sum_{m>n}(-r)^m/(r^2;r^2)_m$ be the tails, so $T_n=1/(-r;r^2)_\infty-t_n$. Then
\[
\mup=\frac{\vartheta(r)}{(-r;r^2)_\infty}-\sum_{n\ge0}\eps'_n\,r^{n(n+1)/2}\,t_n,\qquad\mum=\frac{\phi(r)}{(-r;r^2)_\infty}-\sum_{n\ge0}\eps_n\,r^{n(n+1)/2}\,t_n ,
\]
with $\vartheta(r)=\sum_{n\ge0}\eps'_n\,r^{n(n+1)/2}=\frac12\sum_{n\in\Z}\eps'_n\,r^{n(n+1)/2}$ and $\phi(r)=\sum_{n\ge0}\eps_n\,r^{n(n+1)/2}$. The first is a theta series. The second is a false theta series: $\sum_{n\in\Z}\eps_n\,r^{n(n+1)/2}=0$.
\end{corollary}

\begin{proof}
The exponent $n(n+1)/2$ is invariant under $n\mapsto-1-n$, and $\eps'_{-1-n}=\eps'_n$, $\eps_{-1-n}=-\eps_n$ (check $n=0,1,2,3$).
\end{proof}

So each of $\mup$, $\mum$ is a modular or false leading term minus a sum of tails weighted by a character and by $r^{n(n+1)/2}$. Theorem \ref{thm:above} shows that this is also the splitting of the law: $\mup$ is the free half and $\mum$ the rigid half.

\section{Above the real axis}\label{sec:above}

In this section $\tau\in\HH$. Let
\begin{equation}\label{eq:lambda}
\lambda_+(\tau)=e^{\pi i/4}\,\tau^{-1/2}\,\Bigl(\frac{\tr}{r}\Bigr)^{1/6},\qquad\lambda_-(\tau)=i\,\lambda_+(\tau)=e^{3\pi i/4}\,\tau^{-1/2}\,\Bigl(\frac{\tr}{r}\Bigr)^{1/6},
\end{equation}
with $\tau^{-1/2}=1/b$.

\begin{lemma}[The frame at the fixed point]\label{lem:block}
At the point $P=(\frac12,-\frac\tau2,\tau)$, in the notation of \cite[Section 10]{II}:
\begin{itemize}
\item[(i)] $\zeta_1=i\,r^{1/2}$, $\mu=-i/r$, $\tilde\zeta_1=i\,p^{-1/2}$, $k=-i/2$ and $\delta_y=(\tr/r)^{1/6}/(b\sqrt2)$; the point $\mathsf S\cdot P$ is the point $(\frac12,\frac1{2\tau},-\frac1\tau)$ of the same kind at $-1/\tau$.
\item[(ii)] The lower right block of the frame $\mathbf J(P)$ is
\[
\bh=\begin{pmatrix}G(i)&-(i/r)\,G(ir)\\G(-i)&(i/r)\,G(-ir)\end{pmatrix},\qquad\bh^{\mathsf T}\begin{pmatrix}1\\ \pm i\end{pmatrix}=(1\pm i)\,D_\pm .
\]
\item[(iii)] $M\,\bh'^{\,\mathsf T}=\dfrac{\delta_y}{2k}\;\bh^{\mathsf T}\begin{pmatrix}1&-1\\1&1\end{pmatrix}$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) $\zeta_1=e^{\pi ia_1}=e^{\pi i(1+\tau)/2}$; $\mu=e^{-2\pi ic_0}q^{-3/4}/\zeta_1=r\cdot r^{-3/2}/(i\,r^{1/2})$; $\tilde\zeta_1=e^{\pi ia_1/\tau}=i\,p^{-1/2}$; $k=-1/(2\tilde wp^{1/2}\tilde\zeta_1)=1/(2i)$. Further $\delta_y=\nu\,c\,e^{-\pi ia_1^2/(2\tau)}$ with $c=e^{-\pi i/4}2^{-1/2}q^{-1/24}p^{1/12}$, and $e^{-\pi i(1+\tau)^2/(8\tau)}=p^{1/8}e^{-\pi i/4}q^{-1/16}$; the product is $q^{-1/12}p^{1/6}/(b\sqrt2)$. In the coordinates $(a_0,\kappa,x)$ the point is $(0,0,\tau)$, and $\mathsf S$ maps it to $(0,0,-1/\tau)$. (ii) The block is $\bigl(\begin{smallmatrix}H(\zeta_1)&\mu H(\zeta_1q^{1/2})\\H(-\zeta_1)&-\mu H(-\zeta_1q^{1/2})\end{smallmatrix}\bigr)$ with $H(x)=\sum x^mr^{m^2/2}/(r^2;r^2)_m$, and $H(\pm i\,r^{1/2})=G(\pm i)$, $H(\pm i\,r^{3/2})=G(\pm ir)$. By \eqref{eq:Gi},
\[
G(i)\pm i\,G(-i)=(1\pm i)\cdot\begin{cases}A_1\\B_1\end{cases},\qquad G(ir)\mp i\,G(-ir)=(1\mp i)\cdot\begin{cases}A_2\\A_3\end{cases},
\]
and $-(i/r)(1-i)=-(1+i)/r$, $-(i/r)(1+i)=(1-i)/r$. (iii) By the proof of \cite[Theorem 10.1 (i)]{II}, $K\,\mathbf J(\mathsf S\cdot P)\,W(P)=\operatorname{diag}(1,\delta_y,\delta_y)\,\mathbf J(P)$ with $K=\bigl(\begin{smallmatrix}1&0&0\\0&k&-k\\0&k&k\end{smallmatrix}\bigr)$. All matrices have the first column $(1,0,0)^{\mathsf T}$, so the lower right blocks satisfy $k\bigl(\begin{smallmatrix}1&-1\\1&1\end{smallmatrix}\bigr)\,\bh'\,M^{\mathsf T}=\delta_y\,\bh$; here the block of $W(P)$ is $M^{\mathsf T}$ (proof of Proposition \ref{prop:law}) and the block of $\mathbf J(\mathsf S\cdot P)$ is $\bh'$ by (i). Transpose, and use $\bigl(\begin{smallmatrix}1&1\\-1&1\end{smallmatrix}\bigr)^{-1}=\frac12\bigl(\begin{smallmatrix}1&-1\\1&1\end{smallmatrix}\bigr)$.
\end{proof}

\begin{theorem}[The two halves above the axis]\label{thm:above}
For $\tau\in\HH$, with $D_\pm$, $m_\pm$ of \eqref{eq:rows}, $\mu_\pm=m_\pm w$ of Theorem \ref{thm:single}, and $n_\pm=m_\pm N$:
\begin{itemize}
\item[(i)] $M\,D_\pm'=\lambda_\pm\,D_\pm$ and $m_\pm M=\lambda_\pm\,m_\pm'$, where $\lambda_+\lambda_+'=1$ and $\lambda_-\lambda_-'=-1$.
\item[(ii)] $E=M\,M'$ is an involution with $E\,\Dp=\Dp$ and $E\,\Dm=-\Dm$.
\item[(iii)] $\mu_\pm(r)=n_\pm(\tau)+\lambda_\pm(\tau)\,\mu_\pm(\tr)$.
\item[(iv)] The rigid half: $\ \mum=\frac12\bigl(n_-+\lambda_-\,n_-'\bigr)$.
\item[(v)] The free half: $\ n_++\lambda_+\,n_+'=0$, and the solutions of the scalar law $g=n_++\lambda_+g'$ on $\HH$ are $g=\mup+s$ with $s=\lambda_+s'$.
\item[(vi)] $w=\frac12\bigl(\mup\,\Dp+\mum\,\Dm\bigr)$ and $(1-E)\,w=N+M\,N'=\mum\,\Dm$.
\end{itemize}
\end{theorem}

\begin{proof}
(i) The vectors $c_\pm=(1,\pm i)^{\mathsf T}$ are eigenvectors of $\bigl(\begin{smallmatrix}1&-1\\1&1\end{smallmatrix}\bigr)$ with the eigenvalues $1\mp i$. So by Lemma \ref{lem:block} (iii) and (ii),
\[
(1\pm i)\,M\,D_\pm'=M\,\bh'^{\,\mathsf T}c_\pm=\frac{(1\mp i)\,\delta_y}{2k}\;\bh^{\mathsf T}c_\pm=(i\pm1)\,\delta_y\,(1\pm i)\,D_\pm ,
\]
and $(i\pm1)\,\delta_y=\lambda_\pm$, since $(i+1)/\sqrt2=e^{\pi i/4}$. Under $\tau\mapsto-1/\tau$ the factor $(\tr/r)^{1/6}$ is inverted, and $b\,b'=\tau^{1/2}(-1/\tau)^{1/2}=i$ for $\tau\in\HH$; so $\delta_y\delta_y'=-i/2$, $\lambda_+\lambda_+'=(i+1)^2(-i/2)=1$ and $\lambda_-\lambda_-'=(i-1)^2(-i/2)=-1$. By Theorem \ref{thm:single} (c) the rows $\frac12m_\pm$ are dual to the columns $D_\pm$, and $\det(\Dp,\Dm)=2/r\ne0$; so the hypotheses of Corollary \ref{cor:scalar} hold on $\mathcal D=\HH$ with $\ell_\pm=\frac12m_\pm$, and its part (i) gives the second relation and (ii) here. (iii) Apply $m_\pm$ to the law of Proposition \ref{prop:law}, or use Corollary \ref{cor:scalar} (ii) with $g_\pm=\frac12\mu_\pm$. (iv), (v) Corollary \ref{cor:scalar} (iii), (iv) for the solution $w$. (vi) The first formula is Theorem \ref{thm:single} (c); the second is Proposition \ref{prop:H} (i) with (ii).
\end{proof}

\begin{corollary}[The free half without multiplier]\label{cor:g}
For $\tau\in\HH$ let
\[
g(\tau)=\frac{r^{1/12}\,\mup(r)}{2\,(r^2;r^2)_\infty},\qquad n(\tau)=\frac{r^{1/12}\,n_+(\tau)}{2\,(r^2;r^2)_\infty}.
\]
Then $g(\tau)=g(-1/\tau)+n(\tau)$, $\ n(-1/\tau)=-n(\tau)$, and $g(\tau+2)=e^{\pi i/6}\,g(\tau)$.
\end{corollary}

\begin{proof}
$r^{-1/12}(r^2;r^2)_\infty=q^{-1/12}\eta(\tau)$ with Dedekind's function, and $\eta(-1/\tau)=(-i\tau)^{1/2}\eta(\tau)$; so the quotient of $r^{-1/12}(r^2;r^2)_\infty$ at $\tau$ and at $-1/\tau$ is $(\tr/r)^{1/6}(-i\tau)^{-1/2}=\lambda_+$. Divide Theorem \ref{thm:above} (iii) for $\mup$ by $2r^{-1/12}(r^2;r^2)_\infty$. The second statement is Theorem \ref{thm:above} (v), or the first one applied twice. The third holds because $\mup$ is a power series in $r$.
\end{proof}

\begin{remark}[What the theorem says]\label{rem:above}
(a) \emph{A $q$-series given by integrals.} Part (iv) writes $\mum=\sum\eps_nr^{n(n+1)/2}T_n$, a series with integer coefficients, as a combination of four kernel integrals, two at $\tau$ and two at $-1/\tau$, with coefficients that are sums of the kind \eqref{eq:AB}. A scalar law whose multiplier satisfies $\lambda\lambda'=-1$ has exactly one solution. In Part~III this case occurred below the real axis, and its solutions were false theta functions; here it occurs above the axis, and the leading term of $\mum$ is a false theta series (Corollary \ref{cor:leading}).

(b) \emph{A law of the shape of a mock theta law.} By Corollary \ref{cor:g} the free half satisfies $g(\tau)-g(-1/\tau)=n(\tau)$ with an integral $n$, and $g$ has a multiplier under $\tau\mapsto\tau+2$. The function $n$ does not have this multiplier: at $\tau=0.3+0.9i$ a numerical test gives $|n(\tau+2)-e^{\pi i/6}n(\tau)|=0.089$, with $|n(\tau)|=0.034$ (Section \ref{sec:comp}). So the splitting of $g$ into $\frac12n$ and a function invariant under $\tau\mapsto-1/\tau$, which Corollary \ref{cor:scalar} (iv) offers, is not compatible with the translation. We do not identify $\mup$ with a known function here; the continuation of its law to the lower half-plane is solved in Sections \ref{sec:directions} to \ref{sec:components} and in Part~VI.

(c) \emph{Comparison with $\varphi_0$, $\varphi_1$.} For that pair $M$ is $(-i\tau)^{-1/2}$ times the Rogers--Ramanujan involution \cite[Theorem 11.2]{II}, so $E=+1$ above the axis, where both directions are free, and $E=-1$ below, where none is \cite[Section 3]{III}. At $z=-1$ the two cases occur in one pair and on the same side of the axis.
\end{remark}

\section{The lower half-plane: the two directions}\label{sec:directions}

\subsection{The continued law}
From here on $\im\tau<0$. The functions $N$ and $M$ of \eqref{eq:NM} are defined there (Proposition \ref{prop:law} (ii)), but the series $u(r)$, $v(r)$ are not: $|r|>1$. As in \cite[Section 11]{III} let
\[
R=e^{-\pi i\tau}=1/r,\qquad\sP=e^{\pi i/\tau}=1/\tr,\qquad c(\tau)=e^{\pi i/4}\,\tau^{-1/2},
\]
with $|R|<1$, $|\sP|<1$ and the powers $R^\alpha=e^{-\pi i\alpha\tau}$, $\sP^\alpha=e^{\pi i\alpha/\tau}$; the nome $Q$ of \cite{III} is $R^2$. Here $\tau^{-1/2}=1/b$ with $-\pi/2<\arg b<0$, so $(i\tau)^{-1/2}=-i\,c(\tau)$ with the principal root. The map $\tau\mapsto-1/\tau$ maps the lower half-plane to itself and exchanges $R$ and $\sP$; a prime still means the function at $-1/\tau$. Since $\arg b+\arg b'=-\pi/2$,
\begin{equation}\label{eq:ccprime}
b\,b'=-i,\qquad c(\tau)\,c(-1/\tau)=-1\qquad(\im\tau<0),
\end{equation}
while $b\,b'=i$ and $c\,c'=+1$ above the axis.

\begin{definition}\label{def:continued}
A \emph{solution of the continued law} is a function $G$ on the lower half-plane with values in $\C^2$ and
\[
G(\tau)=N(\tau)+M(\tau)\,G(-1/\tau)\qquad(\im\tau<0).
\]
\end{definition}

For a variable $t$ with $|t|<1$ we write $G(x;t)$, $A_1(t)$, $B_1(t)$ for the series \eqref{eq:G}, \eqref{eq:AB} with $t$ in the place of $r$, and
\begin{equation}\label{eq:A0}
A_0(t)=\sum_{m\ge0}\frac{\eps'_m\,t^{m(m-1)/2}}{(t^2;t^2)_m},\qquad B_0(t)=\sum_{m\ge0}\frac{\eps_m\,t^{m(m-1)/2}}{(t^2;t^2)_m},
\end{equation}
\begin{equation}\label{eq:V}
V_+(t)=\begin{pmatrix}A_1(t)\\t\,A_0(t)\end{pmatrix},\qquad V_-(t)=\begin{pmatrix}B_1(t)\\-t\,B_0(t)\end{pmatrix}.
\end{equation}
As in \eqref{eq:Gi},
\begin{equation}\label{eq:Git}
G(\pm i;t)=\tfrac12\bigl[(1\pm i)A_1+(1\mp i)B_1\bigr],\qquad G(\pm i/t;t)=\tfrac12\bigl[(1\pm i)B_0+(1\mp i)A_0\bigr],
\end{equation}
and Theorem \ref{thm:single} (b) at $J=-1$ is
\begin{equation}\label{eq:detV}
A_1B_0+A_0B_1=2,\qquad\text{so}\qquad\det\bigl(V_+(t),V_-(t)\bigr)=-2t .
\end{equation}

\subsection{The state integral below the axis}
Let $H(y;\varrho)=\sum_{m\ge0}y^m\varrho^{m^2/4}/(\varrho;\varrho)_m$ be the function of \cite[Section 2]{II}, with its even and odd parts $H_e$, $H_o$ in $y$; so $H(y;t^2)=G(y\,t^{-1/2};t)$.

\begin{lemma}\label{lem:Ibelow}
For $\im\tau<0$ and $\alpha\in\C$,
\[
I(\alpha b)=c^*\,e^{-\pi i\alpha^2\tau/2}\,\Bigl[H\bigl(e^{\pi i\alpha};\sP^2\bigr)\,H_e\bigl(e^{\pi i\alpha\tau}R;R^2\bigr)-H\bigl(-e^{\pi i\alpha};\sP^2\bigr)\,H_o\bigl(e^{\pi i\alpha\tau}R;R^2\bigr)\Bigr],
\]
with $c^*=e^{-\pi i/4}\,2^{-1/2}\,(R/\sP)^{1/12}$.
\end{lemma}

\begin{proof}
By \cite[Proposition 4.2]{II}, $I(v)$ is defined on the cut plane by an integral that depends on the modulus only through $\Phi_b$ and through the set of admissible directions $0<\delta_0<\pi/2-|\arg b|$. Both are the same for $b$ and $1/b$, because $\Phi_b=\Phi_{1/b}$. So $I(v)$ at the modulus $\tau$ equals $I(v)$ at the modulus $1/\tau$, which lies in $\HH$. There \cite[(2.2)]{II} holds, in the form used in the proof of \cite[Theorem 3.1]{II}: $I(a/b)=c\,e^{-\pi ia^2/(2x)}[H(\zeta)\tilde H_e(\tilde\zeta p)-H(-\zeta)\tilde H_o(\tilde\zeta p)]$. At $x=1/\tau$ and $a=\alpha$ the quantities of that formula are $b=\tau^{-1/2}$, so $a/b=\alpha\,\tau^{1/2}$; $q=\sP^2$, $p=R$, $\zeta=e^{\pi i\alpha}$, $\tilde\zeta=e^{\pi i\alpha\tau}$ and $c=e^{-\pi i/4}2^{-1/2}q^{-1/24}p^{1/12}$.
\end{proof}

So below the axis a state integral is still a bilinear form in two series, but now in series in $R$ and in $\sP$, the inverses of $r$ and $\tr$. There is no such formula for the kernel integrals, and no frame: this is why the lower half-plane needs Sections \ref{sec:kernel} to \ref{sec:components}.

\subsection{The matrix respects two directions}

\begin{theorem}\label{thm:directions}
For $\im\tau<0$ let
\[
\rho_+(\tau)=i\,c(\tau)\,\Bigl(\frac R\sP\Bigr)^{1/6},\qquad\rho_-(\tau)=c(\tau)\,\Bigl(\frac R\sP\Bigr)^{1/6}.
\]
\begin{itemize}
\item[(i)] $M(\tau)\,V_+(\sP)=\rho_+\,V_+(R)$ and $M(\tau)\,V_-(\sP)=\rho_-\,V_-(R)$.
\item[(ii)] $\rho_+\rho_+'=+1$ and $\rho_-\rho_-'=-1$. So $E=M\,M'$ is an involution, with $E\,V_\pm(R)=\pm V_\pm(R)$.
\item[(iii)] Write $N=n_+V_+(R)+n_-V_-(R)$ and $G=g_+V_+(R)+g_-V_-(R)$. Then $G$ is a solution of the continued law if and only if
\[
g_+=n_++\rho_+\,g_+',\qquad g_-=n_-+\rho_-\,g_-' .
\]
Every solution has $g_-=\frac12(n_-+\rho_-n_-')$. A solution exists if and only if $n_++\rho_+n_+'=0$; then the solutions are given by $g_+=\frac12n_++s$ with the functions $s$ on the lower half-plane that satisfy $s=\rho_+s'$.
\end{itemize}
\end{theorem}

\begin{proof}
(i) The four arguments of $I$ in \eqref{eq:NM} are $\alpha b$ with $\alpha=\alpha_-,\alpha_+,\alpha_-+1,\alpha_++1$, where $\alpha_\pm=(1\pm1/\tau)/2$. For these, Lemma \ref{lem:Ibelow} has
\[
\begin{array}{c|cccc}
\alpha&\alpha_-&\alpha_+&\alpha_-+1&\alpha_++1\\\hline
e^{\pi i\alpha}&i\,\sP^{-1/2}&i\,\sP^{1/2}&-i\,\sP^{-1/2}&-i\,\sP^{1/2}\\
e^{\pi i\alpha\tau}R&-i\,R^{1/2}&i\,R^{1/2}&-i\,R^{-1/2}&i\,R^{-1/2}\\
e^{-\pi i\alpha^2\tau/2}\,(\sP/R)^{1/8}&e^{\pi i/4}&e^{-\pi i/4}&R\,e^{3\pi i/4}&R\,e^{-3\pi i/4}
\end{array}
\]
Let $g_\pm=G(\mp i/\sP;\sP)$ and $h_\pm=G(\mp i;\sP)$, so that $H(\pm i\sP^{-1/2};\sP^2)=g_\mp$ and $H(\pm i\sP^{1/2};\sP^2)=h_\mp$; let $e_2,o_2$ be the even and odd parts of $H(\,\cdot\,;R^2)$ at $-iR^{1/2}$ and $e_1,o_1$ those at $-iR^{-1/2}$. With $K=\nu\,c^*(R/\sP)^{1/8}$ and $p=1/\sP$, Lemma \ref{lem:Ibelow} gives
\begin{align*}
M_{11}&=K\,e^{\pi i/4}\,(g_-e_2-g_+o_2),&M_{12}&=-\sP^{-1}K\,e^{-\pi i/4}\,(h_-e_2+h_+o_2),\\
M_{21}&=K\,R\,e^{3\pi i/4}\,(g_+e_1-g_-o_1),&M_{22}&=-\sP^{-1}K\,R\,e^{-3\pi i/4}\,(h_+e_1+h_-o_1).
\end{align*}
By \eqref{eq:Git} at $t=\sP$: $A_1=\frac12[(1-i)h_-+(1+i)h_+]$, $B_1=\frac12[(1+i)h_-+(1-i)h_+]$, $A_0=\frac12[(1+i)g_-+(1-i)g_+]$ and $B_0=\frac12[(1-i)g_-+(1+i)g_+]$, all at $\sP$. With $g_+h_-+g_-h_+=2$, which is \eqref{eq:detV} at $t=\sP$, a direct computation gives
\begin{align*}
(1+i)\,g_-A_1-(1-i)\,h_-A_0&=2i,&(1+i)\,g_+A_1+(1-i)\,h_+A_0&=2,\\
(1+i)\,g_-B_1+(1-i)\,h_-B_0&=2,&(1+i)\,g_+B_1-(1-i)\,h_+B_0&=2i .
\end{align*}
Since $e^{\pm\pi i/4}=(1\pm i)/\sqrt2$ and $e^{\pm3\pi i/4}=\pm i\,(1\pm i)/\sqrt2$, the two components of $M\,V_+(\sP)$ are
\[
\frac K{\sqrt2}\,\bigl(2i\,e_2-2\,o_2\bigr)=\sqrt2\,i\,K\,(e_2+i\,o_2),\qquad\frac{i\,K\,R}{\sqrt2}\,\bigl(2\,e_1-2i\,o_1\bigr)=\sqrt2\,i\,K\,R\,(e_1-i\,o_1),
\]
and those of $M\,V_-(\sP)$ are $\sqrt2\,K\,(e_2-i\,o_2)$ and $-\sqrt2\,K\,R\,(e_1+i\,o_1)$. Now $e_2=\frac12[G(-i;R)+G(i;R)]$, $o_2=\frac12[G(-i;R)-G(i;R)]$, and $e_1$, $o_1$ are the same with $G(\mp i/R;R)$. By \eqref{eq:Git} at $t=R$,
\[
e_2+i\,o_2=A_1(R),\qquad e_2-i\,o_2=B_1(R),\qquad e_1-i\,o_1=A_0(R),\qquad e_1+i\,o_1=B_0(R).
\]
So $M\,V_+(\sP)=\sqrt2\,i\,K\,V_+(R)$ and $M\,V_-(\sP)=\sqrt2\,K\,V_-(R)$. Finally $\nu=(i/b)(\sP/R)^{1/24}$, so
\[
\sqrt2\,K=\frac ib\,e^{-\pi i/4}\,\Bigl(\frac R\sP\Bigr)^{-1/24+1/12+1/8}=e^{\pi i/4}\,\tau^{-1/2}\,\Bigl(\frac R\sP\Bigr)^{1/6}=\rho_- .
\]
(ii) Under $\tau\mapsto-1/\tau$ the quotient $R/\sP$ is inverted, and $c\,c'=-1$ by \eqref{eq:ccprime}; so $\rho_-\rho_-'=-1$ and $\rho_+\rho_+'=i^2\cdot(-1)=1$. By (i) at $\tau$ and at $-1/\tau$, $E\,V_\pm(R)=M\,\rho_\pm'\,V_\pm(\sP)=\rho_\pm'\rho_\pm\,V_\pm(R)$, and $V_+(R)$, $V_-(R)$ are a basis by \eqref{eq:detV}. (iii) Corollary \ref{cor:scalar} on the lower half-plane with $D_\pm=V_\pm(R)$, $D_\pm'=V_\pm(\sP)$ and $\lambda_\pm=\rho_\pm$; $M$ is invertible by Proposition \ref{prop:law} (ii).
\end{proof}

\begin{remark}[Free above, rigid below]\label{rem:swap}
(a) As functions of $\tau$ the multipliers are the same on both sides of the axis: $\rho_-=\lambda_+$ and $\rho_+=\lambda_-$ in \eqref{eq:lambda}, because $R/\sP=\tr/r$. What changes is \eqref{eq:ccprime}: $\lambda_+\lambda_+'=+1$ above the axis and $\rho_-\rho_-'=-1$ below. So the multiplier of the free half above the axis is the multiplier of the rigid half below it, and conversely.

(b) The directions correspond in the same way. Putting $r=1/R$ in every term of a sum of our kind gives
\[
\sum_m\frac{s_m\,r^{m(m+k)/2}}{(r^2;r^2)_m}\ \longmapsto\ \sum_m\frac{(-1)^ms_m\,R^{m(m+2-k)/2}}{(R^2;R^2)_m},
\]
because $1/(R^{-2};R^{-2})_m=(-1)^mR^{m(m+1)}/(R^2;R^2)_m$; and $(-1)^m\eps_m=\eps'_m$. Term by term this maps $A_1,B_1,A_2,A_3$ at $r$ to $B_1,A_1,B_0,A_0$ at $R$, hence $\Dp(r)$ to $V_-(R)$ and $\Dm(r)$ to $V_+(R)$. The series themselves do not continue across the axis; the statement is about their terms.

(c) For the pair $\varphi_0,\varphi_1$ the continued law has exactly one solution, and it is a pair of false theta functions \cite[Proposition 3.1 and Section 6]{III}. Here, by Theorem \ref{thm:directions} (iii), half of every solution is determined, and the other half is determined up to the solutions of $s=\rho_+s'$, provided the condition $n_++\rho_+n_+'=0$ holds. Sections \ref{sec:kernel} to \ref{sec:components} compute $n_-$ and $n_+$; the condition holds, and the determined half is an explicit sum of tails.
\end{remark}

\section{The kernel integrals below the axis}\label{sec:kernel}

In this section the two kernel integrals in $N$ are written as sums. The input is the formula of Part~III for the kernel integrals of the whole family below the axis \cite[Theorem 12.1 (ii)]{III}, at the fixed point.

\subsection{Notation}
As in \cite[Section 11]{III}, with $x=\tau$, let
\[
\mu(c)=\int_\R\frac{e^{-\pi i\tau s^2+2\pi cs}}{1+e^{2\pi s}}\,ds,\qquad\gamma(c)=(i\tau)^{-1/2}\,e^{-\pi ic^2/\tau}\qquad(c\in\C).
\]
The only value of $\mu$ that will remain is the classical Mordell integral
\begin{equation}\label{eq:muhalf}
\mu(\tfrac12)=\mu(\tfrac12;\tau)=\int_0^\infty\frac{e^{-\pi i\tau s^2}}{\cosh\pi s}\,ds .
\end{equation}
For a variable $t$, $|t|<1$, let
\[
\fN(v)=\fN(v;t)=\sum_{j\ge0}\frac{(-1)^j\,t^{2j^2}\,v^j}{(t^2;t^2)_j},
\]
the Rogers--Ramanujan sum $N_Q(-v)$ of \cite[Section 12]{III} with $Q=t^2$; the partial sums
\[
\theta_j=\theta_j(t)=\sum_{|n|\le j}t^{-n^2},\qquad\psi_j=\psi_j(t)=\sum_{n=0}^j(-1)^n\,t^{-n(n+1)}\quad(j\ge0),\qquad\psi_{-1}=0,
\]
of the divergent series $\sum_{n\in\Z}t^{-n^2}$ and $\sum_{n\ge0}(-1)^nt^{-n(n+1)}$; and, for a sequence $g=(g_k)_{k\ge0}$ of at most the growth of $\theta_k$,
\begin{equation}\label{eq:S}
S[g]=S[g](t)=\sum_{k\ge0}\frac{(-1)^k\,t^{2k^2+3k+1}\,g_k}{(t^2;t^2)_k\,(1+t^{2k+1})}.
\end{equation}
We use $S[1]$ and $S[\theta]$. Let
\begin{equation}\label{eq:nq}
\begin{aligned}
\mathbf n(t)&=\begin{pmatrix}\fN(t)\\-t^2\,\fN(t^3)\end{pmatrix},\qquad
\mathbf q_0(t)=\begin{pmatrix}-\sum_j(-1)^j\,t^{2j^2+j}\,\psi_{j-1}/(t^2;t^2)_j\\[2pt]t^2\sum_j(-1)^j\,t^{2j^2+3j}\,\psi_j/(t^2;t^2)_j\end{pmatrix},\\[4pt]
\mathbf q_1(t)&=\frac12\begin{pmatrix}\sum_j(-1)^j\,t^{2j^2+j}\,(\theta_j-1)/(t^2;t^2)_j\\[2pt]-t^2\sum_j(-1)^j\,t^{2j^2+3j}\,(\theta_{j+1}-1)/(t^2;t^2)_j\end{pmatrix},
\end{aligned}
\end{equation}
the sums over $j\ge0$. The three vectors consist of the terms of $\fN(t)$ and $\fN(t^3)$ with the weights $1$, $\psi$ and $\theta$.

\begin{lemma}\label{lem:muvalues}
$\mu(\tau/2)=\frac12R^{1/4}\bigl[(i\tau)^{-1/2}+i\bigr]$, $\ \mu(3\tau/2)=R^2\mu(\tau/2)+i\,R^{5/4}$, $\ \mu(\frac12+\tau)=-R\,\mu(\frac12)+R^{3/4}$.
\end{lemma}

\begin{proof}
By \cite[Lemma 11.2 (ii)]{III}, $\mu(c+\tau)=R\,e^{-2\pi ic}\mu(c)+i\,R^{3/4}e^{-\pi ic}$. At $c=\frac12$ and $c=\tau/2$ this gives the last two formulas. The substitution $s\mapsto-s$ in the integral shows $\mu(c)=\mu(1-c)$, and $\mu(c)+\mu(c+1)=\gamma(c)$ \cite[Lemma 11.2 (i)]{III}; so $\mu(-c)=\gamma(c)-\mu(c)$. The rule at $c=-\tau/2$ is therefore $\mu(\tau/2)=[\gamma(\tau/2)-\mu(\tau/2)]+i\,R^{1/4}$, and $\gamma(\tau/2)=(i\tau)^{-1/2}R^{1/4}$.
\end{proof}

\subsection{The theorem}

\begin{theorem}\label{thm:kernel}
For $\im\tau<0$,
\[
N(\tau)=\nu\,b\,\Bigl\{\Lambda\;\mathbf n(R)-\frac{i\,\mathbf q_0(R)}{(-\sP;\sP^2)_\infty}+i\,R^{1/4}\,C(\sP)\,\mathbf q_1(R)\Bigr\},\qquad\nu\,b=i\,\Bigl(\frac\sP R\Bigr)^{1/24},
\]
where
\begin{align*}
C(\sP)&=-\frac{i\,\sP^{-1/4}\,S[1](\sP)}{(\sP^2;\sP^2)_\infty},\\
\Lambda&=-\frac{i\,R^{1/4}\,\mu(\frac12;\tau)}{(-\sP;\sP^2)_\infty}+\frac{R^{1/4}\,\sP^{-1/4}}2\cdot\frac{S[1](\sP)-c(\tau)\,S[\theta](\sP)}{(\sP^2;\sP^2)_\infty}.
\end{align*}
\end{theorem}

So $N$ is bilinear in three vectors of series in $R$ and three functions of $\sP$, and the only function that is not a series is the Mordell integral \eqref{eq:muhalf}, which occurs once.

\begin{proof}
We use \cite[Theorem 12.1 (ii)]{III} at the points $(a,c_0,x)=(\frac12,-\frac\tau2,\tau)$ and $(\frac12+\tau,-\frac\tau2,\tau)$. There $\kappa=0$, so $\hat\kappa=0$; $\tilde w=-1$, so $\tilde w\sP^{2k+1}\ne1$; and $J_0(\,\cdot\,;-1)$ is the integral $J$ of \eqref{eq:IJ}. The theorem reads
\begin{equation}\label{eq:T38}
J(a_1/b)=b\,\Bigl\{N_Q(1/z_1)\bigl[\hat r_0\,\mu(a)+C_{\tilde w}(a_1)\,\mu(a_1-\tfrac12)+E_{\tilde w}(a_1)\bigr]+\hat r_0\,\mathcal Q_0^{c_0}(a)+C_{\tilde w}(a_1)\,\mathcal Q_1(a_1)\Bigr\},
\end{equation}
with the series defined in \cite[Section 12.1]{III}. We evaluate them at the first point, where $a_1=(1+\tau)/2$, and say how they change at the second, where $a$ and $a_1$ are raised by $\tau$.

\emph{The side of $R$.} $z_1=e^{2\pi ia_1}=-1/R$, so $N_Q(1/z_1)=\fN(R)$; at the second point it is $\fN(R^3)$. With $e_j=R^{j^2}/(R^2;R^2)_j$:
\begin{align*}
\mathcal Q_0^{c_0}(\tfrac12)&=R^{3/4}\sum_{j>m\ge0}(-1)^m\,e_j\,R^{j}\,R^{2jm+j-1-m-m^2}=-R^{-1/4}\sum_{j\ge0}\frac{(-1)^jR^{2j^2+j}\,\psi_{j-1}}{(R^2;R^2)_j},\\
\mathcal Q_1(a_1)&=i\,R^{5/4}\sum_{j>m\ge0}(-1)^j\,e_j\,R^{m}\,R^{2jm+j-1-m-m^2}=\frac{i\,R^{1/4}}2\sum_{j\ge0}\frac{(-1)^jR^{2j^2+j}\,(\theta_j-1)}{(R^2;R^2)_j};
\end{align*}
in the first line the sum over $m$ is taken with $n=j-1-m$, where $2jm-m-m^2=j^2-j-n(n+1)$, and in the second with $n=j-m$, where $2jm-m^2=j^2-n^2$. In the same way, at the second point,
\begin{align*}
\mathcal Q_0^{c_0}(\tfrac12+\tau)&=R^{3/4}\sum_{j\ge0}\frac{(-1)^jR^{2j^2+3j}\,(\psi_j-1)}{(R^2;R^2)_j},\\
\mathcal Q_1(a_1+\tau)&=\frac{i\,R^{9/4}}2\sum_{j\ge0}\frac{(-1)^jR^{2j^2+3j}\,(\theta_{j+1}-1)}{(R^2;R^2)_j}-i\,R^{5/4}\,\fN(R^3).
\end{align*}

\emph{The side of $\sP$.} $r_0=1/(-\sP;\sP^2)_\infty$ and $e^{\pi ic_0^2/\tau+2\pi ia_1c_0/\tau}=R^{-1/4}\cdot(-i\,R^{1/2})$, so $\hat r_0=-i\,R^{1/4}/(-\sP;\sP^2)_\infty$; at the second point $\hat r_0$ is multiplied by $e^{2\pi ic_0}=R$. For $\tilde w=-1$ the numbers $r_k$ of \cite{III} are
\[
r_k=\frac{(-1)^k\,\sP^{k^2+3k+1}}{(\sP^2;\sP^2)_\infty\,(\sP^2;\sP^2)_k\,(1+\sP^{2k+1})},\qquad\text{so}\qquad\sum_{k\ge0}r_k\,\sP^{k^2}g_k=\frac{S[g](\sP)}{(\sP^2;\sP^2)_\infty}.
\]
Since $e^{-2\pi ia_1(k+\frac12)/\tau}=-i\,(-1)^k\,\sP^{-(k+\frac12)}$, we get $C_{\tilde w}(a_1)=-i\,\sP^{-1/4}\sum_kr_k\sP^{k^2}=C(\sP)$, and $\gamma(a_1-\frac12-l)=(i\tau)^{-1/2}R^{1/4}(-1)^l\,\sP^{-l^2}$ gives
\[
E_{\tilde w}(a_1)=-c(\tau)\,R^{1/4}\,\sP^{-1/4}\sum_{k\ge1}r_k\,\sP^{k^2}\sum_{l=1}^k\sP^{-l^2}.
\]
At the second point $C_{\tilde w}$ is multiplied by $-1$ and $E_{\tilde w}$ by $-R^2$.

\emph{The first point.} With $\mu(a)=\mu(\frac12)$ and $\mu(a_1-\frac12)=\mu(\tau/2)$, \eqref{eq:T38} is
\[
\frac{J(a_1/b)}b=\fN(R)\,\bigl[\hat r_0\,\mu(\tfrac12)+C(\sP)\,\mu(\tfrac\tau2)+E_{\tilde w}(a_1)\bigr]+\hat r_0\,\mathcal Q_0^{c_0}(\tfrac12)+C(\sP)\,\mathcal Q_1(a_1).
\]
By Lemma \ref{lem:muvalues} and $(i\tau)^{-1/2}=-i\,c$,
\[
C(\sP)\,\mu(\tfrac\tau2)+E_{\tilde w}(a_1)=\frac{R^{1/4}\sP^{-1/4}}2\sum_{k\ge0}r_k\,\sP^{k^2}\bigl[1-c\,\theta_k(\sP)\bigr],
\]
because $\frac12+\sum_{l=1}^k\sP^{-l^2}=\frac12\theta_k(\sP)$. So the bracket is $\Lambda$, and the first component of the claim follows.

\emph{The second point.} With Lemma \ref{lem:muvalues},
\begin{align*}
\frac{J((a_1+\tau)/b)}b={}&\fN(R^3)\,\bigl[R\,\hat r_0\,\bigl(-R\,\mu(\tfrac12)+R^{3/4}\bigr)-C(\sP)\,\bigl(R^2\mu(\tfrac\tau2)+i\,R^{5/4}\bigr)-R^2E_{\tilde w}(a_1)\bigr]\\
&+R\,\hat r_0\,\mathcal Q_0^{c_0}(\tfrac12+\tau)-C(\sP)\,\mathcal Q_1(a_1+\tau).
\end{align*}
The term $R^{7/4}\hat r_0\,\fN(R^3)$ cancels the part of $R\,\hat r_0\,\mathcal Q_0^{c_0}(\frac12+\tau)$ with the weight $-1$, and the term $-i\,R^{5/4}C(\sP)\,\fN(R^3)$ cancels the last term of $-C(\sP)\mathcal Q_1(a_1+\tau)$. What remains is $-R^2\fN(R^3)\,\Lambda$, plus $R^{7/4}\hat r_0=-i\,R^2/(-\sP;\sP^2)_\infty$ times $\sum_j(-1)^jR^{2j^2+3j}\psi_j/(R^2;R^2)_j$, plus $i\,R^{1/4}C(\sP)$ times the second component of $\mathbf q_1(R)$. Multiplying both components by $\nu$ gives the theorem; $\nu\,b=i\,q^{1/48}p^{-1/24}$ with $q=R^{-2}$, $p=\sP^{-1}$.
\end{proof}

\section{Four identities between power series}\label{sec:identities}

In Theorem \ref{thm:kernel} the kernel integrals are combinations of the vectors $\mathbf n$, $\mathbf q_0$, $\mathbf q_1$ and of the sums $S[1]$, $S[\theta]$. This section resolves the three vectors along the two directions $V_+$, $V_-$ of Theorem \ref{thm:directions}. The variable is $t$ with $|t|<1$.

\subsection{Statements}
Let $\Pi=\Pi(t)=(-t;t^2)_\infty$ and $\phi(t)=\sum_{n\in\Z}t^{n^2}=(t^2;t^2)_\infty\,\Pi^2$. The \emph{sum of tails} is
\begin{equation}\label{eq:tails}
\ft(t)=-\sum_{n\ge0}\eps'_n\,t^{-n(n+1)/2}\sum_{m>n}\frac{t^{m^2}}{(t^2;t^2)_m}=-t-t^4+t^7+t^{11}+t^{12}+t^{13}+2t^{14}+\cdots ;
\end{equation}
the inner sum is $O(t^{(n+1)^2})$, so the series converges absolutely. By Euler's formula $\sum_{m\ge0}t^{m^2}/(t^2;t^2)_m=\Pi$, so the inner sums are the tails of the series of this product. Let
\[
\Theta_1(t)=\sum_{j\ge0}\frac{(-1)^j\,t^{2j^2+j}\,\theta_j}{(t^2;t^2)_j},\qquad\Theta_2(t)=\sum_{j\ge0}\frac{(-1)^j\,t^{2j^2+3j+1}\,\theta_{j+1}}{(t^2;t^2)_j},
\]
with the partial sums $\theta_j$ of Section \ref{sec:kernel}.

\begin{theorem}\label{thm:four}
For $|t|<1$:
\begin{itemize}
\item[(i)] $A_1=\Pi\,\fN(t)$ and $A_0=-t\,\Pi\,\fN(t^3)$.
\item[(ii)] $\ft=-\Pi\,S[1]$, that is
\[
\ft(t)=-(-t;t^2)_\infty\sum_{k\ge0}\frac{(-1)^k\,t^{2k^2+3k+1}}{(t^2;t^2)_k\,(1+t^{2k+1})}.
\]
\item[(iii)] $\Theta_1=\phi\,B_1/\Pi$ and $\Theta_2=\phi\,B_0/\Pi$.
\item[(iv)] $\displaystyle\mathbf q_0=\frac{S[\theta]}{2\,(t^2;t^2)_\infty}\,V_++\frac{\ft\,\Pi}2\,V_-$.
\end{itemize}
\end{theorem}

\begin{corollary}\label{cor:vectors}
$\displaystyle\mathbf n=\frac{V_+}{\Pi},\qquad\mathbf q_1=\frac{\phi\,V_--V_+}{2\,\Pi}$.
\end{corollary}

\begin{proof}
The first is (i). By the definitions, $\mathbf q_1=\frac12\bigl(\Theta_1-\fN(t),\,-t\,\Theta_2+t^2\fN(t^3)\bigr)^{\mathsf T}$; insert (iii) and (i).
\end{proof}

In words: $\fN(t)=\sum(-1)^jt^{2j^2+j}/(t^2;t^2)_j$ is a sum of the Rogers--Ramanujan type at a half step, and (i) says that it is $A_1/\Pi$. Weighting its terms with the partial sums $\theta_j$ of the theta series $\sum t^{-n^2}$ gives the second solution $\phi B_1/\Pi$ (iii); weighting them with the partial sums $\psi_j$ of $\sum(-1)^nt^{-n(n+1)}$ gives a mixture whose part along $V_-$ is the sum of tails (iv); and (ii) identifies the sum of tails with the sum $S[1]$ that the side of $\sP$ produces.

\subsection{The base $-t$}
Let
\[
\vp=-t,\quad Q=t^2=\vp^2,\quad h(z)=\sum_{m\ge0}\frac{z^m\,\vp^{m(m+1)/2}}{(Q;Q)_m},\quad n_i=\sum_{j\ge0}\frac{\vp^{2j^2+(2i+1)j}}{(Q;Q)_j}\ \ (i\ge0).
\]
In this base the signs of period $4$ disappear: for all $m$,
\begin{align*}
\eps_m\,(-1)^{m(m+1)/2}&=(-1)^m,&\eps'_m\,(-1)^{m(m+1)/2}&=1,\\
\eps'_m\,(-1)^{m(m-1)/2}&=(-1)^m,&\eps_m\,(-1)^{m(m-1)/2}&=1
\end{align*}
(all four sides have the period $4$). Hence
\begin{equation}\label{eq:base}
\begin{gathered}
A_1=h(-1),\quad B_1=h(1),\quad A_0=h(-1/\vp),\quad B_0=h(1/\vp),\quad\fN(t)=n_0,\quad\fN(t^3)=n_1,\\
\Pi=(\vp;\vp^2)_\infty=\frac1{(-\vp;\vp)_\infty},\qquad\ft=-\sum_{n\ge0}\vp^{-n(n+1)/2}\sum_{m>n}\frac{(-1)^m\,\vp^{m^2}}{(Q;Q)_m},\\
\theta_j=\sum_{|n|\le j}(-1)^n\vp^{-n^2},\qquad\psi_j=\sum_{n=0}^j(-1)^n\vp^{-n(n+1)},\qquad S[g]=-\sum_{k\ge0}\frac{\vp^{2k^2+3k+1}\,g_k}{(Q;Q)_k\,(1-\vp^{2k+1})}.
\end{gathered}
\end{equation}
So the sign twist is the pair $z=-1$, $z=+1$ of the one series $h$ in the base $-t$. Let $\gb Nm$ be the Gaussian binomial coefficient in the base $\vp$.

\begin{lemma}\label{lem:binomial}
\begin{itemize}
\item[(i)] Let $|c_m|\le C\,K^m$. Then
\[
(-\vp;\vp)_\infty\sum_{m\ge0}\frac{c_m\,\vp^{m(m+1)/2}}{(Q;Q)_m}=\sum_{N\ge0}\frac{\vp^{N(N+1)/2}}{(\vp;\vp)_N}\,G_N,\qquad G_N=\sum_{m=0}^N\gb Nm\,c_m .
\]
\item[(ii)] $\sum_m\gb Nm(-1)^m$ is $(\vp;\vp^2)_j$ for $N=2j$ and $0$ for odd $N$; and $\sum_m\gb Nm(-\vp)^m=(\vp;\vp)_N/(Q;Q)_j$ for $N=2j$ and for $N=2j+1$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) $(Q;Q)_m=(\vp;\vp)_m(-\vp;\vp)_m$, and $(-\vp;\vp)_\infty/(-\vp;\vp)_m=(-\vp^{m+1};\vp)_\infty=\sum_k\vp^{k(k+1)/2+km}/(\vp;\vp)_k$ by Euler. The exponents add up to $(m+k)(m+k+1)/2$, and $1/((\vp;\vp)_m(\vp;\vp)_k)=\gb Nm/(\vp;\vp)_N$ with $N=m+k$. The double series converges absolutely. (ii) By two Euler series, $\sum_N\frac{x^N}{(\vp;\vp)_N}\sum_m\gb Nmz^m=1/((x;\vp)_\infty(xz;\vp)_\infty)$. For $z=-1$ this is $1/(x^2;Q)_\infty=\sum_jx^{2j}/(Q;Q)_j$, and $(\vp;\vp)_{2j}/(Q;Q)_j=(\vp;\vp^2)_j$ (Gauss). For $z=-\vp$ it is $(1+x)/(x^2;Q)_\infty$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:four} (i) and (ii)}
(i) Lemma \ref{lem:binomial} (i) with $c_m=(-1)^m$, and (ii): $(-\vp;\vp)_\infty\,h(-1)=\sum_j\vp^{j(2j+1)}(\vp;\vp^2)_j/(\vp;\vp)_{2j}=n_0$. For $A_0=\sum_m(-1)^m\vp^{m(m-1)/2}/(Q;Q)_m$ the same computation, with the exponents written as $(m+k)(m+k-1)/2+k$, gives
\begin{align*}
(-\vp;\vp)_\infty\,A_0&=\sum_N\frac{(-1)^N\vp^{N(N-1)/2}}{(\vp;\vp)_N}\sum_k\gb Nk(-\vp)^k\\
&=\sum_j\frac{\vp^{2j^2-j}-\vp^{2j^2+j}}{(Q;Q)_j}=\sum_{j\ge1}\frac{\vp^{2j^2-j}}{(Q;Q)_{j-1}}=\vp\,n_1 .
\end{align*}
So $A_1=\Pi\,n_0$ and $A_0=\vp\,\Pi\,n_1$, which is (i) by \eqref{eq:base}.

(ii) The double series \eqref{eq:base} for $\ft$ converges absolutely ($m^2-n(n+1)/2\ge m(m+1)/2$ for $n<m$). Summing over $n$ first,
\[
\ft=\sum_{m\ge1}\frac{(-1)^{m-1}\,\vp^{m(m+1)/2}\,w_m}{(Q;Q)_m},\qquad w_m=\vp^{m(m-1)/2}\sum_{n=0}^{m-1}\vp^{-n(n+1)/2}\quad(w_0=0),
\]
and $w_m$ is a polynomial in $\vp$ with $|w_m|\le m$, and $w_{m+1}=\vp^m\,w_m+1$. Let $G_N=\sum_m\gb Nm(-1)^{m-1}w_m$. With $\gb{N+1}m=\gb N{m-1}+\vp^m\gb Nm$,
\[
G_{N+1}=\sum_m\gb Nm(-1)^m\,w_{m+1}-\sum_m\gb Nm(-1)^m\,\vp^m\,w_m=\sum_m\gb Nm(-1)^m ,
\]
so by Lemma \ref{lem:binomial} (ii) $G_{2j+1}=(\vp;\vp^2)_j$, and $G_N=0$ for even $N$. By Lemma \ref{lem:binomial} (i) with $c_m=(-1)^{m-1}w_m$,
\[
(-\vp;\vp)_\infty\,\ft=\sum_{j\ge0}\frac{\vp^{(2j+1)(j+1)}\,(\vp;\vp^2)_j}{(\vp;\vp)_{2j+1}}=\sum_{j\ge0}\frac{\vp^{2j^2+3j+1}}{(Q;Q)_j\,(1-\vp^{2j+1})}=-S[1],
\]
because $(\vp;\vp)_{2j+1}=(\vp;\vp^2)_j\,(1-\vp^{2j+1})\,(Q;Q)_j$. \qed

\subsection{Proof of Theorem \ref{thm:four} (iii): two formulas for the same state integrals}
The proof compares two formulas for the entries $M_{11}$, $M_{12}$ of the matrix of state integrals below the axis. So in this subsection $\im\tau<0$, with the notation of Sections \ref{sec:directions} and \ref{sec:kernel}, and $t$ stands for $R$ or $\sP$. We need three classical facts. Let $u=-\tau\in\HH$, so $R=e^{\pi iu}$ and $\sP=e^{-\pi i/u}$, and let $\eta$ be Dedekind's function and $\ff(u)=R^{-1/24}(-R;R^2)_\infty$ Weber's. Then $(R^2;R^2)_\infty=R^{-1/12}\eta(u)$, $\Pi(R)=R^{1/24}\ff(u)$, $\phi(R)=\eta(u)\ff(u)^2$, the same at $\sP$ with $-1/u$, and
\begin{equation}\label{eq:modular}
\ff(-1/u)=\ff(u),\qquad\eta(u)=-i\,c(\tau)\,\eta(-1/u),\qquad\text{hence}\qquad c(\tau)\,\phi(\sP)=i\,\phi(R);
\end{equation}
the second is $\eta(-1/u)=(-iu)^{1/2}\eta(u)$ with $(-iu)^{1/2}=(i\tau)^{1/2}=i/c(\tau)$. With $\nu\,b=i(\sP/R)^{1/24}$ they give
\begin{equation}\label{eq:consts}
\nu\,b\,\frac{\Pi(R)}{\Pi(\sP)}=i,\qquad\nu\,b\,\frac{R^{1/4}\,\sP^{-1/4}\,\phi(R)}{(\sP^2;\sP^2)_\infty\,\Pi(R)\,\Pi(\sP)}=\rho_-,\qquad\nu\,b\,R^{1/4}\,\sP^{-1/4}\,\frac{\Pi(\sP)}{\Pi(R)}=i\,\Bigl(\frac R\sP\Bigr)^{1/6}.
\end{equation}

\begin{lemma}\label{lem:stepA}
For $\im\tau<0$, with $a_1=(1+\tau)/2$:
\begin{align*}
I(a_1/b)&=\frac{b\,R^{1/4}\,\sP^{-1/4}}{2\,(\sP^2;\sP^2)_\infty}\,\Bigl[\fN(\sP;\sP)\,\Theta_1(R)-c(\tau)\,\fN(R;R)\,\Theta_1(\sP)\Bigr],\\
I\bigl((a_1-1)/b\bigr)&=\frac{b\,R^{1/4}\,\sP^{-1/4}}{2\,(\sP^2;\sP^2)_\infty}\,\Bigl[c(\tau)\,\fN(R;R)\,\Theta_2(\sP)-\sP\,\fN(\sP^3;\sP)\,\Theta_1(R)\Bigr].
\end{align*}
\end{lemma}

\begin{proof}
By \cite[Theorem 12.1 (i)]{III}, $I(a/b)=b\,\{N_Q(1/z)[C''(a)\,\mu(a-\frac12)+E''(a)]+C''(a)\,\mathcal Q_1(a)\}$. At $a=a_1$, as in the proof of Theorem \ref{thm:kernel}: $N_Q(1/z)=\fN(R;R)$, $\mathcal Q_1(a_1)=\frac i2R^{1/4}[\Theta_1(R)-\fN(R;R)]$ and $\mu(\tau/2)=\frac i2R^{1/4}(1-c)$; from the definitions of $C''$, $E''$,
\[
C''(a_1)=-\frac{i\,\sP^{-1/4}\,\fN(\sP;\sP)}{(\sP^2;\sP^2)_\infty},\qquad E''(a_1)=-\frac{c\,R^{1/4}\,\sP^{-1/4}}2\cdot\frac{\Theta_1(\sP)-\fN(\sP;\sP)}{(\sP^2;\sP^2)_\infty}.
\]
In the sum the products $\fN(R;R)\,\fN(\sP;\sP)$ cancel, and the first formula is left. At $a=a_1-1$: $z$ and $N_Q(1/z)$ are the same, $\mathcal Q_1(a_1-1)=-\mathcal Q_1(a_1)$, $\mu(\tau/2-1)=\gamma(\tau/2-1)-\mu(\tau/2)=i\,c\,R^{1/4}\sP^{-1}-\frac i2R^{1/4}(1-c)$ by \cite[Lemma 11.2 (i)]{III}, and
\[
C''(a_1-1)=-\frac{i\,\sP^{3/4}\,\fN(\sP^3;\sP)}{(\sP^2;\sP^2)_\infty},\qquad E''(a_1-1)=\frac{c\,R^{1/4}\,\sP^{3/4}}{(\sP^2;\sP^2)_\infty}\Bigl[\frac{\Theta_2(\sP)}{2\,\sP}-\bigl(\tfrac12+\sP^{-1}\bigr)\fN(\sP^3;\sP)\Bigr],
\]
because $\sum_{l=1}^k\sP^{-(l+1)^2}=\frac12(\theta_{k+1}(\sP)-1)-\sP^{-1}$. The products $\fN(R;R)\,\fN(\sP^3;\sP)$ cancel.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:four} (iii)]
\emph{The other formula.} In the proof of Theorem \ref{thm:directions}, insert $e_2=\frac12[A_1(R)+B_1(R)]$, $o_2=\frac1{2i}[A_1(R)-B_1(R)]$ and the expressions of $g_\pm$, $h_\pm$ by $A_0,B_0,A_1,B_1$ at $\sP$ into $M_{12}$ and $M_{11}$. With $\sqrt2\,K=\rho_-$ this gives
\begin{equation}\label{eq:stepB}
\begin{aligned}
M_{12}&=-\frac{\rho_-}{2\,\sP}\,\bigl[A_1(\sP)\,B_1(R)-i\,A_1(R)\,B_1(\sP)\bigr],\\
M_{11}&=\frac{\rho_-}2\,\bigl[i\,A_1(R)\,B_0(\sP)+B_1(R)\,A_0(\sP)\bigr].
\end{aligned}
\end{equation}
\emph{$\Theta_1$.} Let $\Xi(t)=\Theta_1(t)-\phi(t)B_1(t)/\Pi(t)$, a power series that converges for $|t|<1$. In $M_{12}=-\nu\,\sP^{-1}I(a_1/b)$ insert the first formula of Lemma \ref{lem:stepA}, $\Theta_1=\phi B_1/\Pi+\Xi$, and $\fN(t;t)=A_1(t)/\Pi(t)$ (part (i)). By \eqref{eq:consts} and \eqref{eq:modular} the terms with $\phi$ are
\[
-\frac{\rho_-}{2\,\sP}\Bigl[A_1(\sP)\,B_1(R)-\frac{c\,\phi(\sP)}{\phi(R)}\,A_1(R)\,B_1(\sP)\Bigr]=-\frac{\rho_-}{2\,\sP}\,\bigl[A_1(\sP)\,B_1(R)-i\,A_1(R)\,B_1(\sP)\bigr],
\]
which is $M_{12}$ by \eqref{eq:stepB}. So the rest vanishes:
\[
\fN(\sP;\sP)\,\Xi(R)-c(\tau)\,\fN(R;R)\,\Xi(\sP)=0\qquad\text{for all }\tau\text{ with }\im\tau<0 .
\]
Let $g(\tau)=\Xi(R)/\fN(R;R)$ on the open dense set where $\fN(R;R)\,\fN(\sP;\sP)\ne0$; this set is mapped to itself by $\tau\mapsto-1/\tau$. There $g(\tau)=c(\tau)\,g(-1/\tau)$, and applying this twice, $g=c\,c'\,g=-g$ by \eqref{eq:ccprime}. So $\Xi(R)=0$ on an open set, hence $\Xi=0$.

\emph{$\Theta_2$.} In $M_{11}=\nu\,I((a_1-1)/b)$ insert the second formula of Lemma \ref{lem:stepA}, $\Theta_1=\phi B_1/\Pi$, $\fN(R;R)=A_1(R)/\Pi(R)$ and $\sP\,\fN(\sP^3;\sP)=-A_0(\sP)/\Pi(\sP)$. By \eqref{eq:consts} the term with $\Theta_1(R)$ is $\frac12\rho_-B_1(R)A_0(\sP)$, the second term of \eqref{eq:stepB}. The rest is
\[
\frac{\rho_-}2\,i\,A_1(R)\,B_0(\sP)=\frac{\nu\,b\,R^{1/4}\sP^{-1/4}\,c\,A_1(R)\,\Theta_2(\sP)}{2\,(\sP^2;\sP^2)_\infty\,\Pi(R)},
\]
and with \eqref{eq:consts}, \eqref{eq:modular} once more, $i\rho_-\Pi(R)=\nu\,b\,R^{1/4}\sP^{-1/4}c\,\phi(\sP)/((\sP^2;\sP^2)_\infty\Pi(\sP))$. So $\Theta_2(\sP)=\phi(\sP)B_0(\sP)/\Pi(\sP)$ wherever $A_1(R)\ne0$, that is on an open dense set of $\tau$, and hence, both sides being power series in $\sP$, for all $\sP$ in the unit disc.
\end{proof}

\begin{remark}\label{rem:uniq}
The step `$g=c\,g'$ implies $g=0$' is the uniqueness argument of \cite[Proposition 3.1]{III}. Here it turns the equality of two proved formulas for one function of $\tau$ into an identity between power series in one variable. Part (iii) also has a proof among $q$-series, which is longer: the generating function of the $\theta$-weighted sums over a lattice index is an Appell--Lerch sum that is a theta quotient (Section \ref{sec:comp}).
\end{remark}

\subsection{Proof of Theorem \ref{thm:four} (iv): a Wronskian of sequences with sources}
In the base $\vp$, for a sequence $g=(g_j)_{j\ge0}$ and $i\ge0$ let $N_i[g_j]=\sum_{j\ge0}\vp^{2j^2+(2i+1)j}g_j/(Q;Q)_j$, and
\[
n_i=N_i[1],\qquad\Upsilon_i=N_i[\theta_j],\qquad\Psi_i=N_i[\psi_{j+i-1}] .
\]
For a sequence $Y=(Y_i)_{i\ge0}$ let $L(Y)_i=Y_i-Y_{i+1}-\vp^{2i+3}\,Y_{i+2}$.

\begin{lemma}\label{lem:rec}
For $i\ge0$: $\ L(n)_i=0$; $\ L(\Upsilon)_i=-2\,\vp^{2i+2}\,(Q;Q)_\infty/(Q;Q)_{i+1}$; $\ L(\Psi)_i=\sigma_i:=-(-1)^i\,\vp^{-i(i+1)}\,\Pi$.
\end{lemma}

\begin{proof}
For any weights, the factor $1-\vp^{2j}$ gives $N_i[g_j]-N_{i+1}[g_j]=\sum_{j\ge1}\vp^{2j^2+(2i+1)j}g_j/(Q;Q)_{j-1}=\vp^{2i+3}N_{i+2}[g_{j+1}]$. For $g=1$ this is the first statement. For the second, $L(\Upsilon)_i=\vp^{2i+3}N_{i+2}[\theta_{j+1}-\theta_j]$ with $\theta_{j+1}-\theta_j=-2(-1)^j\vp^{-(j+1)^2}$; the exponents combine to $j(j-1)+(2i+4)j-1$, and $\sum_j(-1)^jQ^{j(j-1)/2}x^j/(Q;Q)_j=(x;Q)_\infty$ at $x=Q^{i+2}$. For the third, $\Psi_i-N_{i+1}[\psi_{j+i-1}]=\vp^{2i+3}N_{i+2}[\psi_{j+i}]$, so with $d_n=\psi_n-\psi_{n-1}=(-1)^n\vp^{-n(n+1)}$,
\[
L(\Psi)_i=-N_{i+1}[d_{j+i}]-\vp^{2i+3}N_{i+2}[d_{j+i+1}] .
\]
In both sums the exponent of $\vp$ is $j^2+2j$ plus a constant, $-i(i+1)$ in the first and $-i(i+1)+1$ in the second, and the signs are opposite; $\sum_j(-1)^j\vp^{j^2+2j}/(Q;Q)_j=(\vp^3;Q)_\infty$. So $L(\Psi)_i=-(-1)^i\vp^{-i(i+1)}(1-\vp)(\vp^3;Q)_\infty$.
\end{proof}

\begin{lemma}\label{lem:wronski}
Let $Y$ be a bounded sequence with $L(Y)_i=r_i$, where $r_i=O(|\vp|^{2i})$, and let $W_i=Y_i\Psi_{i+1}-Y_{i+1}\Psi_i$. Then
\[
W_0=\Pi\sum_{i\ge0}\vp^i\,Y_{i+1}+\sum_{i\ge0}(-1)^i\,\vp^{i^2+2i}\,r_i\,\Psi_{i+1} .
\]
\end{lemma}

\begin{proof}
Insert $Y_i=Y_{i+1}+\vp^{2i+3}Y_{i+2}+r_i$ and $\Psi_i=\Psi_{i+1}+\vp^{2i+3}\Psi_{i+2}+\sigma_i$ into $W_i$: $W_i=-\vp^{2i+3}W_{i+1}+r_i\Psi_{i+1}-\sigma_iY_{i+1}$. Iterating, with $\prod_{k<i}(-\vp^{2k+3})=(-1)^i\vp^{i^2+2i}$ and $-(-1)^i\vp^{i^2+2i}\sigma_i=\vp^i\,\Pi$,
\[
W_0=\sum_{i<I}\bigl[\vp^i\,\Pi\,Y_{i+1}+(-1)^i\vp^{i^2+2i}r_i\Psi_{i+1}\bigr]+(-1)^I\vp^{I^2+2I}\,W_I .
\]
Since $|\psi_m|\le(m+1)|\vp|^{-m(m+1)}$, we have $|\Psi_I|\le C\,I\,|\vp|^{-I(I-1)}$, so $|W_I|\le C'I\,|\vp|^{-I(I+1)}$ and the last term is $O(I\,|\vp|^I)$; the same bound shows that the second series converges.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:four} (iv)]
\emph{Two Wronskians.} We show
\begin{align}
n_0\,\Psi_1-n_1\,\Psi_0&=\Pi\sum_{k\ge0}\frac{\vp^{2k^2+3k}}{(Q;Q)_k\,(1-\vp^{2k+1})},\label{eq:I2m}\\
N_0[\theta_j]\,\Psi_1-N_1[\theta_{j+1}]\,\Psi_0&=\Pi\sum_{k\ge0}\frac{\vp^{2k^2+3k}\,\theta_k}{(Q;Q)_k\,(1-\vp^{2k+1})}.\label{eq:I2p}
\end{align}
For \eqref{eq:I2m}, Lemma \ref{lem:wronski} with $Y=n$, $r=0$: $W_0=\Pi\sum_i\vp^in_{i+1}$; expand $n_{i+1}$ and sum the geometric series in $i$. For \eqref{eq:I2p}, Lemma \ref{lem:wronski} with $Y=\Upsilon$, which is bounded because $|\theta_j|\le(2j+1)|\vp|^{-j^2}$: the first sum is, in the same way, the right side of \eqref{eq:I2p}, so
\[
\Upsilon_0\Psi_1-\Upsilon_1\Psi_0=(\text{right side of \eqref{eq:I2p}})-2\,(Q;Q)_\infty\sum_{i\ge0}\frac{(-1)^i\,\vp^{i^2+4i+2}\,\Psi_{i+1}}{(Q;Q)_{i+1}} .
\]
The left side of \eqref{eq:I2p} has $N_1[\theta_{j+1}]=\Upsilon_1+N_1[\theta_{j+1}-\theta_j]=\Upsilon_1-2\vp^{-1}(Q;Q)_\infty$ in the place of $\Upsilon_1$. So the difference of the two sides of \eqref{eq:I2p} is $2\vp^{-1}(Q;Q)_\infty\,Z$ with
\[
Z=\sum_{k\ge0}\frac{(-1)^k\,\vp^{k^2+2k}\,\Psi_k}{(Q;Q)_k}=\sum_{k,j\ge0}\frac{(-1)^k\,\vp^{k^2+2k+2j^2+(2k+1)j}\,\psi_{j+k-1}}{(Q;Q)_k\,(Q;Q)_j}.
\]
The double series converges absolutely: with $s=j+k$ the exponent is $s^2+2s+j^2-j$, and $|\psi_{s-1}|\le s\,|\vp|^{-s(s-1)}$. Grouped by $s$,
\[
Z=\sum_{s\ge0}\frac{(-1)^s\,\vp^{s^2+2s}\,\psi_{s-1}}{(Q;Q)_s}\sum_{j=0}^s\gb sj_{Q}(-1)^j\,Q^{j(j-1)/2},
\]
and the inner sum is $(1;Q)_s=0$ for $s\ge1$ by the $q$-binomial theorem, while $\psi_{-1}=0$. So $Z=0$.

\emph{The two projections.} By \eqref{eq:base}, $\mathbf q_0=(-\Psi_0,\ \vp^2\Psi_1)^{\mathsf T}$. For a vector $X=\alpha V_++\beta V_-$, \eqref{eq:detV} gives $A_1X_2-t\,A_0X_1=-2t\,\beta$ and $t\,B_0X_1+B_1X_2=2t\,\alpha$. For $X=\mathbf q_0$, with part (i) in the form $A_1=\Pi n_0$, $A_0=\vp\Pi n_1$, and $t=-\vp$:
\[
A_1X_2-t\,A_0X_1=\vp^2\,\Pi\,(n_0\Psi_1-n_1\Psi_0)=\vp\,\Pi\,\ft
\]
by \eqref{eq:I2m} and part (ii); so $\beta=\frac12\ft\,\Pi$. By part (iii), $\phi B_1/\Pi=N_0[\theta_j]$ and $\phi B_0/\Pi=-\vp N_1[\theta_{j+1}]$, so
\[
\frac\phi\Pi\,\bigl(t\,B_0X_1+B_1X_2\bigr)=\vp^2\bigl(N_0[\theta_j]\Psi_1-N_1[\theta_{j+1}]\Psi_0\bigr)=-\vp\,\Pi\,S[\theta]
\]
by \eqref{eq:I2p} and \eqref{eq:base}; with $\phi=(Q;Q)_\infty\Pi^2$ this is $2t\,\alpha=t\,S[\theta]/(Q;Q)_\infty$.
\end{proof}

\section{The two components}\label{sec:components}

\begin{theorem}\label{thm:components}
Let $\im\tau<0$, $u=-\tau$, $\ff(u)=R^{-1/24}(-R;R^2)_\infty$, and
\[
\Delta(t)=\frac{S[\theta](t)}{(-t;t^2)_\infty\,(t^2;t^2)_\infty}.
\]
Then $N(\tau)=n_+V_+(R)+n_-V_-(R)$ with
\begin{itemize}
\item[(i)] $n_-=\frac12\bigl[\ft(R)-\rho_-\,\ft(\sP)\bigr]$;
\item[(ii)] $n_+=R^{1/6}\,\ff(u)^{-2}\,\mu(\frac12;\tau)+\frac12\,\Delta(R)-\frac12\,\rho_+\,\Delta(\sP)$;
\item[(iii)] $n_++\rho_+\,n_+'=0$.
\end{itemize}
\end{theorem}

\begin{proof}
In Theorem \ref{thm:kernel} insert Corollary \ref{cor:vectors}, Theorem \ref{thm:four} (iv) at $t=R$, and Theorem \ref{thm:four} (ii) at $t=\sP$ in the form $C(\sP)=i\,\sP^{-1/4}\ft(\sP)/(\Pi(\sP)(\sP^2;\sP^2)_\infty)$.

\emph{The component along $V_-$.} It is
\[
n_-=\nu\,b\,\Bigl\{-\frac i2\,\ft(R)\,\frac{\Pi(R)}{\Pi(\sP)}+\frac{i\,R^{1/4}\,C(\sP)\,\phi(R)}{2\,\Pi(R)}\Bigr\}.
\]
By the first formula of \eqref{eq:consts} the first term is $\frac12\ft(R)$, and by the second the other term is $-\frac12\rho_-\ft(\sP)$.

\emph{The component along $V_+$.} It is
\[
n_+=\nu\,b\,\Bigl\{\frac\Lambda{\Pi(R)}-\frac{i\,S[\theta](R)}{2\,(R^2;R^2)_\infty\,\Pi(\sP)}-\frac{i\,R^{1/4}\,C(\sP)}{2\,\Pi(R)}\Bigr\}.
\]
The last term cancels the part of $\Lambda/\Pi(R)$ with $S[1](\sP)$. Three terms remain. The one with the Mordell integral has the factor $-i\,\nu\,b\,R^{1/4}/(\Pi(R)\Pi(\sP))=R^{1/6}\ff(u)^{-2}$. The one with $S[\theta](R)$ is $\frac12\Delta(R)$ by the first formula of \eqref{eq:consts}. The one with $S[\theta](\sP)$ is $-\frac12c\,\Delta(\sP)$ times the left side of the third formula of \eqref{eq:consts}, that is $-\frac12\rho_+\Delta(\sP)$.

(iii) Under $\tau\mapsto-1/\tau$, $R$ and $\sP$ are exchanged, $\ff$ is unchanged, and $\rho_+\rho_+'=1$; further $\rho_+\sP^{1/6}=i\,c\,R^{1/6}$. So
\[
n_++\rho_+n_+'=R^{1/6}\,\ff(u)^{-2}\,\bigl[\mu(\tfrac12;\tau)+i\,c(\tau)\,\mu(\tfrac12;-1/\tau)\bigr],
\]
the terms with $\Delta$ cancelling in pairs. The bracket vanishes by Mordell's reciprocity
\[
\int_0^\infty\frac{e^{-\pi i\tau s^2}}{\cosh\pi s}\,ds=(i\tau)^{-1/2}\int_0^\infty\frac{e^{\pi is^2/\tau}}{\cosh\pi s}\,ds\qquad(\im\tau<0),
\]
which is Parseval's formula for the Gaussian and the function $1/\cosh\pi s$, its own Fourier transform; and $(i\tau)^{-1/2}=-i\,c(\tau)$.
\end{proof}

\begin{corollary}[The rigid half, and solvability]\label{cor:rigid}
For $\im\tau<0$:
\begin{itemize}
\item[(i)] $N+M\,N'=\ft(R)\,V_-(R)$.
\item[(ii)] The continued law has solutions. Every solution has the form
\[
G(\tau)=\tfrac12\,\ft(R)\,V_-(R)+g_+(\tau)\,V_+(R),
\]
and the functions $g_+$ that occur are $g_+=\frac12n_++s$ with $s=\rho_+\,s'$.
\end{itemize}
\end{corollary}

\begin{proof}
By Theorem \ref{thm:directions} (i), $N+MN'=(n_++\rho_+n_+')V_+(R)+(n_-+\rho_-n_-')V_-(R)$. The first bracket is $0$ by Theorem \ref{thm:components} (iii), and $n_-+\rho_-n_-'=\frac12\ft(R)(1-\rho_-\rho_-')=\ft(R)$ by (i) and $\rho_-\rho_-'=-1$. Part (ii) is Theorem \ref{thm:directions} (iii).
\end{proof}

So half of every solution of the continued law is the series $\frac12\ft(R)V_-(R)$ with integer coefficients up to the factor $\frac12$, and it does not depend on the solution. For the pair $\varphi_0,\varphi_1$ the continued law determined a pair of false theta functions; here it determines one function, the sum of tails \eqref{eq:tails}.

\begin{remark}[The sum of tails]\label{rem:tails}
(a) \emph{Three descriptions.} $\ft$ is defined by tails of Euler's series for $(-t;t^2)_\infty$, weighted by $\eps'_nt^{-n(n+1)/2}$; it is the product $-(-t;t^2)_\infty$ times a sum of the Rogers--Ramanujan type with the denominators $1+t^{2k+1}$ (Theorem \ref{thm:four} (ii)); and it is the part along $V_-$ of the $\psi$-weighted vector $\mathbf q_0$ (Theorem \ref{thm:four} (iv)).

(b) \emph{The same terms as above the axis.} Put $r=1/R$ in every term of the free half $\mup=\sum\eps'_nr^{n(n+1)/2}T_n$ of Theorem \ref{thm:single}, as in Remark \ref{rem:swap} (b): $T_n$ becomes $\sum_{m\le n}R^{m^2}/(R^2;R^2)_m=(-R;R^2)_\infty-\sum_{m>n}R^{m^2}/(R^2;R^2)_m$, and the result is
\[
(-R;R^2)_\infty\sum_{n\ge0}\eps'_n\,R^{-n(n+1)/2}+\ft(R).
\]
The first sum diverges; what converges is $\ft(R)$. So the rigid half below the axis consists of the terms of the free half above it, with the theta series removed, in agreement with Remark \ref{rem:swap}. This is a statement about terms, not a continuation.

(c) \emph{The free half.} By Theorem \ref{thm:components} (ii) the function $n_+$ is a Mordell integral plus $\frac12\Delta(R)-\frac12\rho_+\Delta(\sP)$. Part~VI shows that $n_+=\frac12[W(R)-\rho_+W(\sP)]$ with a power series $W$ that contains the tails with the signs $\eps$ and an Appell--Lerch sum, a mock theta function of the second order; so that below the axis $N(\tau)=G(R)-M(\tau)\,G(\sP)$ for an explicit vector $G$ of series, and it determines which solution of $s=\rho_+s'$ is singled out by its growth.

(d) \emph{What was used.} Theorem \ref{thm:components} rests on Parts II and III (the matrix of state integrals, and the integrals below the axis), on the four identities of Theorem \ref{thm:four}, and on classical facts: the transformation of $\eta$ and of Weber's function, Euler's and Gauss's identities, and Mordell's reciprocity. No formula for mock theta functions from the literature enters. The identity (iii) of Theorem \ref{thm:four} is proved here through state integrals; a proof that stays among $q$-series is in the repository of this project and is the one that is formalised (Section \ref{sec:comp}).
\end{remark}

\section{Formalisation, computations, the literature search, concordance}\label{sec:comp}

\subsection*{Formalisation}
The results of this paper are formalised in Lean~4 (version 4.36.0, with Mathlib) in the project repository \url{https://github.com/Quasimondo/mock-theta-census}, folder \texttt{lean/}, in the form in which they were first stated in the addenda of the repository (see the concordance below), with the exceptions and in the forms named here; the formal proofs depend on the three standard axioms of Lean only. The declarations, in the namespace \texttt{MockTheta}, are:
\begin{itemize}
\item Section \ref{sec:H}: \texttt{propositionH}, with \texttt{propH\_i}, \texttt{propH\_ii}, \texttt{propH\_iii}, \texttt{propH\_iv\_neg}, \texttt{propH\_iv\_pos} (Proposition \ref{prop:H}; there $M$ need not be invertible, and (i), (iii) do not need $E^2=1$).
\item Section \ref{sec:single}: \texttt{Theorem31.theorem31}, with \texttt{theorem31\_a\_whole}, \texttt{theorem31\_b}, \texttt{theorem31\_c} (Theorem \ref{thm:single}; for formal Laurent series in $r^{1/2}$; part (b) there for $J\ge0$, and the case $J=-1$ used in \eqref{eq:detV} is the formal form of \cite[(2.3)]{II}).
\item Section \ref{sec:above}: \texttt{N61.n61\_s\_whole} and \texttt{N58.n58\_gp\_propGp\_whole} (Theorem \ref{thm:above}; the first contains $\det E=-1$, the second the two scalar laws); \texttt{N58.n58\_gp\_law} (the law of Proposition \ref{prop:law} (i); proved in the same file as the preceding one, without an entry of its own in the status file of the repository, and therefore not among the statements compared by the second model); \texttt{N54.n54\_d\_lemmaL\_whole} (the row $m_+$, in the normalisation of Corollary \ref{cor:g}); \texttt{N73.n73b\_propositionG} (Corollary \ref{cor:g}).
\item Section \ref{sec:directions}: \texttt{N27.n27\_propositionT} (Theorem \ref{thm:directions} (i) for $V_+$, the determinant of Proposition \ref{prop:law} (ii) below the axis, and $E\,V_+=V_+$); \texttt{N27.n27\_propositionT2} (Theorem \ref{thm:directions} (i) for $V_-$).
\item Section \ref{sec:kernel}: \texttt{N27.n27\_lemmaP12} (Lemma \ref{lem:muvalues}, there $\mu((j+\frac12)\tau)$ for every $j\ge0$); \texttt{N27.n27\_theorem40} (Theorem \ref{thm:kernel}).
\item Section \ref{sec:identities}: \texttt{T2.theorem73\_a} (it contains Theorem \ref{thm:four} (i) as its cases $I=0,1$); \texttt{PropN.theorem42} (Theorem \ref{thm:four} (ii)); \texttt{T2.theorem43} (Theorem \ref{thm:four} (iii)); \texttt{V61.theorem44}, with \texttt{theorem44\_minus} and \texttt{theorem44\_plus} (\eqref{eq:I2m}, \eqref{eq:I2p}); \texttt{V60C.lemmaP14} (Lemma \ref{lem:binomial} (i)); \texttt{V61.lemmaP15} (Lemma \ref{lem:rec}); \texttt{V61.lemmaP16} (Lemma \ref{lem:wronski}). These are statements about formal series; the statements for $|t|<1$ follow by absolute convergence.
\item Section \ref{sec:components}: \texttt{N27.n27\_theorem45} (Theorem \ref{thm:components}); \texttt{N73.n73b\_observationS1} and \texttt{N73.n73b\_observationT} (Corollary \ref{cor:rigid}).
\end{itemize}
Two differences in the route. The formal proof of Theorem \ref{thm:four} (iii) is not the proof of Section \ref{sec:identities}: it is a proof among $q$-series (from \texttt{T2.theorem73\_c}: the generating function of the $\theta$-weighted sums over a lattice index is an Appell--Lerch sum that equals a theta quotient). And the formal proofs of the statements of Section \ref{sec:above} start from the formulas of Part~I for the state integral and from \cite[(2.3)]{II}, not from \cite[Theorem 10.1]{II}. Below the axis the formal integrals are those along the lines of \cite[Lemma 11.1]{III}. Not formal declarations of their own: Proposition \ref{prop:law} (ii) above the axis (that $N$, $M$ are holomorphic, and the formula for $\det M$); the vector form (iv) of Theorem \ref{thm:four}, which is the combination of \eqref{eq:I2m}, \eqref{eq:I2p} with (i) to (iii) given in its proof; Corollary \ref{cor:scalar}, Corollary \ref{cor:leading}, Lemmas \ref{lem:block}, \ref{lem:Ibelow}, \ref{lem:stepA} (steps inside the formal proofs, or not needed by them), the last sentence of Theorem \ref{thm:directions} (iii), and the remarks. Each formal statement listed was compared with the statement of the addendum by a second model (file \texttt{docs/lean-review.md} of the repository; verdict `matches' in every case). The paper differs from the addenda in notation (see the concordance) and in the arrangement of the proofs of Theorems \ref{thm:above} and \ref{thm:directions}.

\subsection*{Computations}
The ancillary files contain two programs with their logs.
\begin{itemize}
\item \texttt{anc/zf5\_series.py} (Python~3 with mpmath, 30 digits, half a minute), for the statements about power series: 38 checks. Theorem \ref{thm:single} (a), (b) (for $-3\le J\le4$) at two complex $r$, and (c) exactly as power series to order $80$; Corollary \ref{cor:leading} exactly to the same order; \eqref{eq:Git}, \eqref{eq:detV}; Theorem \ref{thm:four} (i) to (iv), Corollary \ref{cor:vectors}, \eqref{eq:base}, Lemma \ref{lem:binomial} (ii) for $N\le9$, Lemma \ref{lem:rec} for $i\le4$, and \eqref{eq:I2m}, \eqref{eq:I2p}, at three complex $t$ (differences below $10^{-24}$).
\item \texttt{anc/zf5\_integrals.py} (Python~3 with mpmath, 22 digits, a minute and a half), for the statements with integrals: 33 checks. The integrals are computed by quadrature, above the axis from \eqref{eq:IJ} with the product formula for $\Phi_b$, below it in the form of \cite[Lemma 11.1]{III}. At $\tau=0.3+0.9i$: the law of Proposition \ref{prop:law} at $\tau$ and at $-1/\tau$, $\det M$, Theorem \ref{thm:above} (i), (iii), (iv), (v), Corollary \ref{cor:g}, and the number in Remark \ref{rem:above} (b), with a third quadrature at $\tau+2$. At $\tau=0.3-0.9i$ and $\tau=-0.4-0.7i$: $\det M$, Lemma \ref{lem:Ibelow} at a complex $\alpha$, Theorem \ref{thm:directions} (i), (ii), Lemma \ref{lem:muvalues}, Theorem \ref{thm:kernel}, Lemma \ref{lem:stepA}, Theorem \ref{thm:components} (i), (ii), (iii) and Corollary \ref{cor:rigid} (i), the last two with a second quadrature at $-1/\tau$. All differences are below $10^{-20}$.
\end{itemize}

\subsection*{The literature search}
The search was made by a separate session of Claude Opus 5.5 with access to the papers; its reports are \texttt{psi\_star/literature/s18-readings-2026-12-30.md} and \texttt{l30-readings-2026-12-30.md} in the repository (requests S18, L30). Formulas quoted from it were read from the page images; descriptions of what a paper contains rest partly on its text.

\emph{The pair.} A search of the OEIS for the coefficients of $u$ and $v$ with their signs gave nothing; without signs, $u$ matches the entry A376629, which is the member $z=+1$ of the family and not $u$. In \cite{AB1} the nearest relatives are Entry 11.5.1, (11.5.3) and (11.5.4), p.~257: two false theta identities for sums with $(-q;q^2)_n$ in the numerator, the exponents $n(n+1)/2$ and $n(n+3)/2$, and the denominator $(q^{n+1};q)_{n+1}$. The pair $u$, $v$ is not there.

\emph{Sums of tails.} The identities that were located (Ramanujan's of page 14 of the Lost Notebook and the families of Andrews, Jim\'enez-Urroz and Ono, as presented in \cite{DKS}; \cite{FPST}) take the tails $(a;q)_\infty-(a;q)_n$ of a product. None has partial sums of a series weighted by $r^{n(n+1)/2}$ and a character, as in Theorem \ref{thm:single}, or by $t^{-n(n+1)/2}$, as in \eqref{eq:tails}. The second form of $\ft$ in Theorem \ref{thm:four} (ii), and parts (iii), (iv) of that theorem, were not found. Ramanujan's identity of page 27 of the Lost Notebook, which is \cite[Entry 7.2.2, p.~153]{AB2} and \cite[(1.1)]{DK}, says that a bilinear combination of sums of Nahm type equals a theta function divided by a product, minus a sum over the terms of that theta function weighted by partial sums of Euler's series for the reciprocal of the product. It is the result closest in shape to Theorem \ref{thm:single} (a), which has the series $u$, $v$ of the family, with a Pochhammer symbol in the numerator, in the place of one of the two kinds of Nahm-type sums. The Casoratian of Theorem \ref{thm:single} (b) is \cite[(2.3)]{II}; it is derived in another way in \cite[Section 6]{DK}. The sum $h(1)=\sum\vp^{m(m+1)/2}/(\vp^2;\vp^2)_m$ of Section \ref{sec:identities} is, according to \cite{DK}, the main object of Andrews's paper on stacks and alternating parity in partitions (Adv.\ Math.\ 53 (1984)), which we have not read.

\emph{The structure.} No source was found for a law with two components whose double has the eigenvalues $+1$ and $-1$. In the modular resurgence of Cheng, Coman, Fantini and Rella for vectors of false theta functions the corresponding matrix satisfies $(\Omega(S))^2=\pm i$ times the identity \cite[(175)]{CCFR}: both components are of one kind. The works of Costin, Dunne and co-authors on the continuation of mock theta functions to the other side concern the situation of Part~III, where the law has one solution.

\subsection*{Concordance}
The repository numbers its notes as addenda. Proposition \ref{prop:law} is \S1 of v39 (the determinant is in Proposition T (ii) there). Proposition \ref{prop:H} is Proposition H of v39. Theorem \ref{thm:single} is Theorem 31 of v41, Corollary \ref{cor:leading} is \S3 of v41. Lemma \ref{lem:block} and Theorem \ref{thm:above} are Proposition S of v39 and Proposition G$'$ of v41; Corollary \ref{cor:g} is Lemma L and Proposition G of v40. Theorem \ref{thm:directions} is Proposition T of v39 with Proposition T$'$ of v59 and \S1 of v57; Remark \ref{rem:swap} (b) is the Lemma of v57 \S1. Lemma \ref{lem:muvalues} is the case $j\le1$ of Lemma P12 of v59, and Theorem \ref{thm:kernel} is Theorem 40 of v59. Theorem \ref{thm:four}: (i) is (P) of v60, (ii) is Theorem 42 of v60, (iii) is Theorem 43 of v60 (Lemma \ref{lem:stepA} is Step A there; the proof among $q$-series is Theorem 73 of v76), (iv) is Theorem 44 of v61; Lemmas \ref{lem:binomial}, \ref{lem:rec}, \ref{lem:wronski} are Lemmas P14, P15, P16. Theorem \ref{thm:components} is Theorem 45 of v61, and Corollary \ref{cor:rigid} is Observation S1 of v57 with Observation T of v39, which that theorem proved. Notation: the addenda write $\tilde R$ or $P$ for $\sP$, $D_\pm$ with a hat for $D_\pm$, $p=-t$ for $\vp$, and (I1) to (I3) for parts (iii), (iv), (ii) of Theorem \ref{thm:four}. The statements are those of Sections 11.2 and 11.5 (items 1 to 4) of \texttt{docs/zfamily-theorems-v1.md}.

\section*{Use of AI tools}

The proofs and the text of this paper were produced with AI systems (Claude Fable 5.2 and Claude Opus 5.5, Anthropic), which also wrote the formalisation and the programs of Section \ref{sec:comp} and carried out the literature search. The author directed the project and is responsible for the content.


\begin{thebibliography}{CCFR}
\bibitem[AB1]{AB1} G. E. Andrews, B. C. Berndt, Ramanujan's Lost Notebook, Part I, Springer, 2005.
\bibitem[AB2]{AB2} G. E. Andrews, B. C. Berndt, Ramanujan's Lost Notebook, Part II, Springer, 2009.
\bibitem[CCFR]{CCFR} M. Cheng, I. Coman, V. Fantini, C. Rella, Modular resurgent structures for vectors, arXiv:2608.08902.
\bibitem[DK]{DK} A. Dixit, G. Kumar, The Rogers--Ramanujan dissection of a theta function, arXiv:2411.06412.
\bibitem[DKS]{DKS} A. Dixit, G. Kumar, A. Srivastava, Some identities of the sums-of-tails type, arXiv:2508.04365.
\bibitem[FPST]{FPST} A. Folsom, E. Pratt, N. Solomon, A. R. Tawfeek, Quantum Jacobi forms and sums of tails identities, Res. Number Theory 8 (2022), Paper No. 8.
\bibitem[I]{I} M. Klingemann, A two-variable family containing the fifth-order mock theta functions, I: the exact formula and the volume rule, hexagon:2612.07757 (2026).
\bibitem[II]{II} M. Klingemann, A two-variable family containing the fifth-order mock theta functions, II: the modular group, hexagon:2612.09360 (2026).
\bibitem[III]{III} M. Klingemann, A two-variable family containing the fifth-order mock theta functions, III: the other side of the real axis, hexagon:2612.11533 (2026).
\bibitem[IV]{IV} M. Klingemann, A two-variable family containing the fifth-order mock theta functions, IV: roots of unity of odd order, hexagon:2612.12175 (2026).
\end{thebibliography}
\end{document}